\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathpazo}

\usepackage{amssymb,mathrsfs}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Ordinary flatness of smooth interval projections},
  pdfauthor={Qingyun Zeng},
  pdfsubject={Ordinary algebraic flatness of real smooth interval projections},
  pdfkeywords={Smooth function rings, flatness, Hilbert-Schmidt factorization, syzygies}
}

\newtheorem{theorem}{Theorem}

\DeclareMathOperator{\HS}{HS}
\DeclareMathOperator{\Ran}{Ran}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathcal E}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\begin{document}
\raggedbottom

\title{Ordinary flatness of smooth interval projections}
\author{Qingyun Zeng}
\address{Department of Mathematics,
  University of Pennsylvania, Philadelphia, PA 19104}
\email{qze@math.upenn.edu}
\date{December 21, 2026}

\begin{abstract}
Let \(I\) be a nonempty open real interval and \(Y\subset\R^k\) open,
with \(k\) finite. Coordinate pullback makes \(C^\infty(I\times Y)\)
flat over \(C^\infty(I)\). The smooth germ extension
\(\E_1\to\E_{1+k}\) is also flat. Both results concern ordinary
algebraic tensor products.

We encode each smooth family of relations over \(Y\) as a curve of
Hilbert--Schmidt operators with finite-dimensional output. We factor
the curve with a fixed number of columns spanning its image at each
point, even where the rank drops. The proof combines rational
factorization on intervals, induction on rank and quantitative gluing
across the set of infinite-order zeros. This yields a finite family of
base relations valid for all parameters.

Together with two companion results, we obtain a sharp threshold for
Euclidean projections with positive-dimensional fibers. Flatness holds
exactly in base dimensions zero and one. For smooth submersions of
finite-dimensional, Hausdorff, second countable manifolds
without boundary, nonflatness holds globally and at every source germ
when the source is nonempty, the base has dimension at least two
and the fibers have positive dimension.
\end{abstract}

\maketitle
{\small\tableofcontents}

\section{Introduction}\label{sec:introduction}

Let \(I\subset\R\) be an open interval and \(Y\subset\R^k\) an open set.
The coordinate projection \(\pi:I\times Y\to I\) defines an ordinary
ring homomorphism
\[
 \pi^*:C^\infty(I)\longrightarrow C^\infty(I\times Y),
 \qquad f\longmapsto ((x,y)\longmapsto f(x)).
\]
Steffens discusses the flatness question for smooth projections in
\cite[Proposition~4.0.2(2)(a), pp.~153--154]{Steffens2023}.
For an interval base we prove algebraic flatness. The distinction
between ordinary and completed tensor products matters here. A tensor
in the ordinary product is a finite sum, so the proof must produce
finite expressions even for families depending on all of \(Y\).

Write \(\E_n\) for the ring of germs at the origin of real smooth
functions on \(\R^n\).

\begin{theorem}\label{thm:flatness}
Let \(I\) be a nonempty open real interval, let \(k\geq0\) be finite,
and let \(Y\subset\R^k\) be open. Then \(C^\infty(I\times Y)\) is flat
over \(C^\infty(I)\) under coordinate pullback. The smooth germ
extension \(\E_1\to\E_{1+k}\) is flat for every finite \(k\geq0\).
These statements use ordinary algebraic tensor products.
\end{theorem}

In particular, \(C^\infty(\R^2)\) is flat over \(C^\infty(\R)\)
under the first-coordinate projection. Both \(I\) and \(Y\) may be
unbounded, and \(Y\) may be disconnected or empty. In the empty case
the target module is zero.

The companion papers \cite{ZengPlanar2026,ZengNonflatness2026}
prove nonflatness in base dimension two and in base dimensions at
least three, respectively. Section~\ref{sec:dimension-threshold}
combines these results with Theorem~\ref{thm:flatness} to determine
the exact dimension threshold for Euclidean projections. For a
submersion with nonempty source, base dimension at least two and
positive-dimensional fibers, the submersion theorem gives nonflatness
on germs at every source point. We use compatible cutoffs to turn one
such germ relation into a global witness.

Our proof of flatness bounds the number of base relations needed to
express a given family. Put
\[
 W_q=\frac{6^{q+1}-6}{5}\qquad(q\geq0).
\]
We also write \(w_q=W_q\). For the rank induction, \(W_0=0\) and
\[
 N_r=1+W_{r-1},\qquad W_r=6N_r\qquad(r\geq1).
\]

\begin{theorem}[Finite relation lifting]\label{thm:relations}
Let \(A\in C^\infty(I;\R^{p\times q})\) and
\(B\in C^\infty(I\times Y;\R^q)\), with \(p,q\geq0\) finite and
\(A(x)B(x,y)=0\). There are smooth global functions
\[
 C:I\longrightarrow\R^{q\times 2W_q},
 \qquad H:I\times Y\longrightarrow\R^{2W_q}
\]
such that \(AC=0\) and \(B=CH\).
Near each point of \(I\), the width can be taken to be \(W_q\),
on one base neighborhood retaining the whole original \(Y\).
For \(q=0\), these are empty factorizations.
\end{theorem}

Each column of \(C\) is a relation among the columns of \(A\).
The bound depends only on \(q\), but the columns may depend on \(B\).
This distinction allows the kernel module to be infinitely generated.
Applying the theorem to every finite row and tensoring the corresponding
ideal presentations gives Theorem~\ref{thm:flatness}.

To construct \(C\), we encode \(B\) as a smooth operator curve \(X\)
with \(\Ran X(x)\subseteq\ker A(x)\). The next theorem produces
finitely many smooth columns in that image. Smoothness of operator
curves refers to the Hilbert--Schmidt norm.

\begin{theorem}[Smooth image factors]\label{thm:image-factors}
Fix finite integers \(d\geq0\) and \(0\leq r\leq d\). For each
\(m\geq0\) there are a finite integer \(R=R(d,r,m)\) and a constant
\(K=K(d,r,m)\) with the following property.
For every real Hilbert space \(\mathscr H\) and every smooth curve
\[
 X:(-2,2)\longrightarrow\HS(\mathscr H,\R^d),
 \qquad \operatorname{rank}X(t)\leq r,
\]
there are smooth factors on \(U_*=(-9/8,9/8)\),
\[
 C:U_*\longrightarrow\R^{d\times W_r},
 \qquad L:U_*\longrightarrow\HS(\mathscr H,\R^{W_r}),
\]
such that \(X=CL\) and \(\Ran C(t)\subseteq\Ran X(t)\) at every point.
Both factors are flat on
\[
 E_X=\{t:X^{(j)}(t)=0\text{ for every }j\geq0\},
\]
within \(U_*\), and
\[
 \|C\|_{C^m([-1,1])}+\|L\|_{C^m([-1,1])}
 \leq K\sqrt{\|X\|_{C^R([-7/4,7/4])}}.
\]
Finite left matrices use Frobenius norm. The width and domain are
fixed before \(m\); the selected pair may depend on \(m\).
\end{theorem}

\subsection*{Outline of the proof}

Section~\ref{sec:rational} treats rational matrices on a closed
interval. To preserve the image at rank drops, we work with the
module generated by the columns over the ring of regular rational
functions. Passing to the generic rational span can lose this information.

Section~\ref{sec:smooth} proves Theorem~\ref{thm:image-factors} by
induction on rank. The rational theorem and the lower-rank case give
uniform local factors wherever some derivative has a prescribed lower
bound. We glue these factors across isolated zeros of arbitrarily
high finite order and then across the closed set of infinite-order
zeros.

We use smooth division by a scalar germ regular in one distinguished
variable. Malgrange states the formula in
\cite[Section~5, (1)]{Malgrange1963I} and reduces its proof in
Section~6 of the same expos\'e to a special case of
\cite[Theorem~1]{Malgrange1963IV}. Section~\ref{sec:smooth} derives
the Banach-valued extension on a common neighborhood, the finite-order
division estimates and the quantitative gluing argument.

Section~\ref{sec:flatness} constructs the operator curve and proves
Theorems~\ref{thm:relations} and~\ref{thm:flatness}. A partition of
unity on the base doubles the local width and gives global relations.
For germs, we work with representatives on one product neighborhood.
Equation prefixes \(R\), \(S\) and \(F\) distinguish the rational,
smooth and finite-relation parts.

\subsection*{Scope}

The positive theorem concerns real functions on interval products and
the corresponding point germs. The global case of nonproduct
submersions onto one-dimensional manifolds, complex coefficients and
optimal bounds for the widths and derivative losses lie outside its scope.

\section{Rational factors on a closed interval}\label{sec:rational}

\setcounter{equation}{0}
\renewcommand{\theequation}{R.\arabic{equation}}
\renewcommand{\theHequation}{R.\arabic{equation}}

\subsection*{The real factorization theorem}\label{rational-setup-1}

Fix positive integers \(b,q\), nonnegative integers \(D,m,r\) with
\(r\leq\min(b,q)\), and a real number \(a>0\). Put \(I=[-a,a]\).
For a real rational matrix \(F\) regular on \(I\), set
\begin{equation}
\|F\|_k
=\max_{0\le j\le k}\ \max_{t\in I}
 \left(\sum_{\mu,\nu}|F_{\mu\nu}^{(j)}(t)|^2\right)^{1/2}.
\label{eq:rational-1}
\end{equation} The empty matrix has norm zero. Equivalent Frobenius \(C^k\)
norms only change the constants.

\textbf{Theorem.} There exist nonnegative integers \(s,E\) and a constant
\(K_*>0\) depending only on \(b,q,D,a,r,m\) with the following property.
Let \(M\) be a \(b\)-by-\(q\) real rational matrix regular on \(I\), of
generic rank \(r\), with numerator and denominator degrees at most \(D\)
in each entry. Then \(M\) admits rational factors
\[C\in\operatorname{Mat}_{b\times r}(\mathbb R(t)),\qquad
L\in\operatorname{Mat}_{r\times q}(\mathbb R(t))\] regular on \(I\), with entry
numerators and denominators of degrees at most \(E\), satisfying \begin{equation}
M=CL,\qquad
\operatorname{Ran}C(t)=\operatorname{Ran}M(t)\quad(t\in I),
\label{eq:rational-2}
\end{equation} and \begin{equation}
\|C\|_m+\|L\|_m\le K_*\sqrt{\|M\|_s}.
\label{eq:rational-3}
\end{equation} Cancelling common factors can only lower the degrees. The estimate
is uniform in the coefficients, the sizes of the denominators and the
separation of the roots. The pointwise rank may drop.

\subsection*{Valuation notation}\label{rational-setup-2}

In the intermediate algebraic arguments, \(K\supset\mathbb R\) is real closed,
\(V\subset K\) is a convex valuation ring, \(\mathfrak m\) its maximal ideal,
\(\kappa=V/\mathfrak m\) its ordered residue field, and \(\nu\) its additive valuation.
Set \(\nu(0)=+\infty\) and \(I_a(K)=\{t\in K:-a\le t\le a\}\).
All polynomial and rational degrees are ordinary finite integers.

For a regular scalar rational function \(f\), write \[\mu_j(f)=\max_{t\in I_a(K)}|f^{(j)}(t)|.\]
Define \begin{equation}
\begin{aligned}
D_a(K)&=K[t]_{\{q:q(t)\ne0\ \text{for all }t\in I_a(K)\}},\\
\mathscr B_a(K,V)
&=V[t]_{\{q:\bar q(u)\ne0\ \text{for all }u\in I_a(\kappa)\}},\\
\mathscr I_a(K,V)
&=\{f\in D_a(K):\mu_j(f)\in V\ \text{for all integers }j\ge0\}.
\end{aligned}
\label{eq:rational-4}
\end{equation}

\subsection*{Proof structure and foundations}\label{rational-setup-3}

Suppose a sequence of normalized matrices violated every uniform
estimate. In an ultraproduct, each derivative of fixed order would be
bounded, so every entry would belong to \(\mathscr I_a\) for the
valuation ring of finite elements. Only finitely many coefficients are
needed to define the matrix. This gives a field of finite valuation rank
and makes induction on that rank possible.

For a rational subspace \(U\subset K(t)^n\), we first prove freeness of
\(U\cap\mathscr B_a^n\) by excluding poles above the residue interval.
In valuation rank one, Taylor expansion gives
\(\mathscr I_a=\mathscr B_a\). In higher rank, we pass through a
rank-one coarsening and adjust the resulting lattice to obtain a basis
of \(U\cap\mathscr I_a^n\). A final lattice adjustment recovers the
original column module and hence the image at each point.
Section~\ref{sec:rational-8} transfers the resulting factors back to
the real matrices.

We use standard facts about principal ideal domains, ordered and
real-closed fields, first-order transfer, model-completeness of
real-closed fields and Łoś's theorem. For the interval calculations we
transfer existence of maxima and the division estimate
\eqref{eq:rational-15} from the reals. This avoids any compactness
assumption on a non-Archimedean interval.

\subsection{Valuation foundations}\label{sec:rational-1}

\subsubsection{Convexity, real constants, and real-closed
residues}\label{sec:rational-1-1}

A convex valuation ring contains every element with absolute value at most a positive
integer. Thus \(\mathbb R\subset V\), and every nonzero real constant is a unit. Also,
\begin{equation}
0<x\le y\quad\Longrightarrow\quad \nu(x)\ge\nu(y),
\label{eq:rational-5}
\end{equation} because \(x/y\in V\).

The ideal \(\mathfrak m\) is convex: if \(0\le x\le y\) and \(\nu(y)>0\), then
\eqref{eq:rational-5} gives \(\nu(x)>0\). Consequently \(\kappa\) is an ordered field,
and reduction is order preserving on \(V\).

The residue field is real closed. A positive residue has a positive unit
lift \(x\) whose square root in \(K\) is a unit and reduces to a square root.
Lift a monic odd-degree residue polynomial to a monic polynomial with coefficients in
\(V\). It has a root \(z\in K\). If \(\nu(z)<0\), its leading term has strictly smaller
valuation than every other term, which is impossible for a zero sum. Hence \(z\in V\),
and reduction supplies a root of the original residue polynomial. The usual
square-root/odd-root characterization of real closedness applies.

Since nonzero real constants are units, \(\mathbb R\) embeds in every residue field
used below.

\subsubsection{Complex extension}\label{sec:rational-1-2}

For \(z=x+iy\in K(i)\), put \(|z|=(x^2+y^2)^{1/2}\). The inequalities
\[\max(|x|,|y|)\le |z|\le\sqrt2\max(|x|,|y|)\] and the fact that \(\sqrt2\) is a unit
give \begin{equation}
\nu_{\mathbb C}(x+iy)=\nu(|x+iy|)
=\min(\nu(x),\nu(y)).
\label{eq:rational-6}
\end{equation} Multiplicativity follows from \(|zw|=|z||w|\) and the valuation
inequality from the triangle inequality. The value group is unchanged. The
valuation ring and maximal ideal are \[V_{\mathbb C}=V+iV,\qquad
\mathfrak m_{\mathbb C}=\mathfrak m+i\mathfrak m,\] so its residue field is
\(\kappa(i)\).

We also write \(\nu\) for this extension. An integral complex number
has real residue \(\alpha\) precisely when its
real part reduces to \(\alpha\) and its imaginary part to zero.

\subsubsection{Gauss valuation and normalized roots}\label{sec:rational-1-3}

For a nonzero polynomial \(p\), define \(\nu_G(p)\) to be the minimum valuation of its
coefficients. Dividing each of two polynomials by a coefficient of minimum valuation
gives integral polynomials with nonzero reductions. Their reductions have nonzero
product. Therefore \begin{equation}
\nu_G(pq)=\nu_G(p)+\nu_G(q).
\label{eq:rational-7}
\end{equation} The argument applies over both \(K\) and \(K(i)\), at arbitrary
valuation rank.

Thus the Gauss valuation extends to \(K(t)\) by \[\nu_G(p/q)=\nu_G(p)-\nu_G(q).\] Its
valuation ring has residue field \(\kappa(t)\): scale \(q\) to Gauss value zero and, for an integral
rational function, reduce \(p/q\) to \(\bar p/\bar q\). Every element of \(\kappa(t)\)
lifts, and the kernel consists exactly of positive-Gauss-value elements.

\textbf{Root reduction fact.} If \(q\in V[t]\) has Gauss value zero and
\(\bar q(\alpha)=0\), where \(\alpha\in\kappa(i)\), then \(q\) has an integral root
\(\lambda\in K(i)\) with residue \(\alpha\).

To prove this, factor \(q\) over \(K(i)\). For each root, use the Gauss-normalized factor
\[h_\lambda(t)=
\begin{cases}
t-\lambda,&\nu_{\mathbb C}(\lambda)\ge0,\\
1-t/\lambda,&\nu_{\mathbb C}(\lambda)<0.
\end{cases}\] Each factor has Gauss value zero.
Thus \[q=u\prod_\lambda h_\lambda,\qquad \nu_{\mathbb C}(u)=0.\] The second kind of
factor reduces to \(1\), whereas the first reduces to \(t-\bar\lambda\). Consequently
\begin{equation}
\bar q=\bar u\prod_{\lambda\ {\rm integral}}(t-\bar\lambda).
\label{eq:rational-8}
\end{equation} This yields the required root even if the degree drops on reduction.

\subsubsection{Finite-rank coarsening and valuation composition}\label{sec:rational-1-4}

Convex subgroups of an ordered abelian group are linearly ordered by inclusion. If two
were incomparable, comparing positive elements in their respective differences would
contradict convexity of one of the subgroups.

Suppose \(\Gamma\) has finite rank \(h>1\), and let \(\Delta\) be its largest proper
convex subgroup. The quotient valuation \(w\) with value group \(\Gamma/\Delta\) has
rank one. Its ring \(V_w\) is convex. Write \[\pi:V_w\longrightarrow K_0\] for its
residue map. Section~\ref{sec:rational-1-1} shows that \(K_0\) is real closed.

For a nonzero residue \(\bar x\), a lift has \(w(x)=0\), hence \(\nu(x)\in\Delta\). If
two such lifts differ by an element of \(\mathfrak m_w\), their difference has finer
value larger than every element of \(\Delta\). They therefore have the same finer value.
This defines a residual valuation \[\nu_0(\bar x)=\nu(x)\] with value group \(\Delta\),
rank \(h-1\), and ring \[V_0=\pi(V).\] This ring is convex: strict inequalities between
residues lift to the corresponding strict inequalities, so convexity follows from that
of \(V\); the case of equal residues is immediate.

An element of \(\mathfrak m_w\) has positive finer value, so \(\mathfrak m_w\subset V\).
It follows, including the zero-residue case, that \begin{equation}
V=\{x\in V_w:\pi(x)\in V_0\}.
\label{eq:rational-9}
\end{equation}

A rank-one value group is Archimedean in the required sense: for every \(\gamma>0\), the
values \(n\gamma\) are cofinal upwards. Otherwise the subgroup consisting of elements
whose absolute value is bounded by an integer multiple of \(\gamma\) would be a nonzero
proper convex subgroup.

\subsubsection{Finite parameters imply finite valuation rank}\label{sec:rational-1-5}

Let \(\mathbb F\supset\mathbb R\) be real closed, and let \(K\) be the relative
algebraic closure inside \(\mathbb F\) of \[\mathbb R(a_1,\ldots,a_p).\] This relative
algebraic closure is real closed: positive square roots and roots of odd-degree
polynomials in \(\mathbb F\) remain algebraic over the original field.

The finite elements \[\mathcal O_{\mathbb F}
=\{x\in\mathbb F: |x|\le n\text{ for some positive integer }n\}\] form a convex valuation
ring. Indeed, the finite elements are closed under addition and multiplication,
and each element outside the ring has inverse of absolute value at most \(1\).
Its restriction \(V=K\cap\mathcal O_{\mathbb F}\) is a convex
valuation ring trivial on \(\mathbb R\).

If the values \(\nu(x_1),\ldots,\nu(x_\ell)\) are rationally independent, different
monomials in the \(x_j\) have different valuations. In any nonzero polynomial with real
coefficients evaluated at these elements, the term of minimum valuation is unique, so
the value cannot vanish. Thus
the \(x_j\) are algebraically independent over \(\mathbb R\), and \begin{equation}
\operatorname{ratrank}\Gamma
\le\operatorname{trdeg}_{\mathbb R}K\le p.
\label{eq:rational-10}
\end{equation}

Every chain \[0=\Delta_0\subsetneq\Delta_1\subsetneq\cdots\subsetneq\Delta_\ell\] of
convex subgroups gives \(\ell\) rationally independent values: choose positive
\(\gamma_j\in\Delta_j\setminus\Delta_{j-1}\). In a rational relation, clear denominators
and take the largest index with nonzero coefficient. An integer multiple of its
\(\gamma_j\) would lie in \(\Delta_{j-1}\), which is impossible. Here convex subgroups
are pure because \(n\gamma\in\Delta\) implies \(|\gamma|\le |n\gamma|\), hence
\(\gamma\in\Delta\).

Thus the valuation rank is at most the rational rank, hence at most \(p\).

\subsection{Interval rings and calculus}\label{sec:rational-2}

\subsubsection{Regular functions, reduction, and units}\label{sec:rational-2-1}

Over a real-closed field, every irreducible polynomial factor is either linear or a
quadratic with no real root. The first localization in \eqref{eq:rational-4} inverts all
quadratic factors and all linear factors with root outside the closed interval. Hence \(D_a(K)\) is a PID,
and its nonzero prime ideals are \begin{equation}
(t-\alpha),\qquad \alpha\in I_a(K).
\label{eq:rational-11}
\end{equation} A regular rational function is a unit of \(D_a(K)\) exactly when it is
nowhere zero on this interval.

For \(t\in I_a(K)\) we have \(t\in V\) and \(\bar t\in I_a(\kappa)\). A denominator
allowed in \(\mathscr B_a\) takes a unit value at every such \(t\). Thus
\(\mathscr B_a\subset D_a(K)\).

Reduction gives a surjection \begin{equation}
\mathscr B_a(K,V)\longrightarrow D_a(\kappa).
\label{eq:rational-12}
\end{equation} Indeed, lift the finitely many coefficients of a residue numerator and of
a denominator nonvanishing on the residue interval. The lifted denominator is allowed
by definition. The kernel is \(\mathfrak m\mathscr B_a\): if \(p/q\) reduces
to zero, every coefficient of \(p\) lies in \(\mathfrak m\). For nonzero \(p\), a
coefficient \(c\) of minimum valuation satisfies \(p=c p_1\) with \(p_1\in V[t]\); hence
\(p/q\in\mathfrak m\mathscr B_a\). The converse is immediate.

Reduction also lifts units in the following sense.
\begin{equation}
h\in\mathscr B_a,\quad \bar h\in D_a(\kappa)^\times
\quad\Longrightarrow\quad h\in\mathscr B_a^\times.
\label{eq:rational-13}
\end{equation} Write \(h=p/q\) with \(p\in V[t]\) and \(q\) allowed. Since \(\bar q\)
has no zero on the residue interval and \(\bar p/\bar q\) is a unit, \(\bar p\) has no
zero there either. Thus \(p\) is also an allowed denominator, and
\(h^{-1}=q/p\in\mathscr B_a\).

In particular, any lift over \(\mathscr B_a\) of a matrix in
\(\operatorname{GL}_r(D_a(\kappa))\) is invertible over \(\mathscr B_a\): its
determinant reduces to a unit, and the adjugate formula applies.

The interval-ring reduction \eqref{eq:rational-12} has image \(D_a(\kappa)\).
Gauss reduction has residue field \(\kappa(t)\).

\subsubsection{Maxima and ring closure}\label{sec:rational-2-2}

For fixed degrees and derivative order \(j\), existence of \(\mu_j(f)\)
is first order in the language of ordered fields. We require the
denominators to be nonzero on \([-a,a]\) and quantify a point where
\(|f^{(j)}|\) attains its maximum. The assertion holds over \(\mathbb R\)
and hence over every real-closed field.

The usual sum and Leibniz inequalities for the \(\mu_j\), together with convexity of
\(V\), show that \(\mathscr I_a\) is a ring. It contains \(V[t]\). Moreover,
\begin{equation}
\mathscr B_a(K,V)\subset\mathscr I_a(K,V)
\label{eq:rational-14}
\end{equation} at arbitrary valuation rank: every derivative of \(p/q\in\mathscr B_a\)
can be represented by polynomials with integral coefficients and a denominator that takes
unit values throughout the interval. Its value at a maximizing point belongs to \(V\).

\subsubsection{Division at any interval point}\label{sec:rational-2-3}

If \(g\in D_a(K)\), \(\alpha\in I_a(K)\), and \(g(\alpha)=0\), then \(g/(t-\alpha)\)
belongs to \(D_a(K)\), by cancellation of the linear factor in its numerator. For every
\(j\ge0\), \begin{equation}
\mu_j\left(\frac{g}{t-\alpha}\right)
\le \frac{1}{j+1}\mu_{j+1}(g).
\label{eq:rational-15}
\end{equation} Over \(\mathbb R\), the removable quotient satisfies
\[\frac{g(t)}{t-\alpha}
=\int_0^1 g'(\alpha+u(t-\alpha))\,du.\] Its \(j\)-th derivative is the integral with
integrand \(u^j g^{(j+1)}(\alpha+u(t-\alpha))\), giving \eqref{eq:rational-15}. The
segment stays in the interval even when \(\alpha\) is an endpoint. For fixed degrees
and \(j\), \eqref{eq:rational-15} is a first-order assertion about rational functions,
so it transfers to \(K\).

Thus division by \(t-\alpha\) preserves \(\mathscr I_a\) for functions
vanishing at \(\alpha\).

\subsection{\texorpdfstring{Arbitrary-rank saturation over
\(\mathscr B_a\)}{Arbitrary-rank saturation over B(a)}}\label{sec:rational-3}

\textbf{Lemma.} Let \(V\) have arbitrary rank and \(U\subset K(t)^n\)
be a rational subspace of dimension \(r\). The module
\(N_U=U\cap\mathscr B_a(K,V)^n\) is free of rank \(r\).
It has a basis whose reductions form a basis of the image of \(N_U\) in
\(D_a(\kappa)^n\).

The case \(r=0\) is immediate. Assume \(r>0\).

\subsubsection{\texorpdfstring{The residue image has generic rank
\(r\)}{The residue image has generic rank r}}\label{sec:rational-3-1}

Let \(A\) be an \(n\)-by-\(r\) rational basis matrix of \(U\). Among its nonzero
\(r\)-row minors choose \(A_J\) with determinant of minimum Gauss valuation. Then
\[H=A A_J^{-1}\] has identity rows at \(J\). Each other entry is, up to sign, an
\(r\)-row minor of \(A\) divided by \(\det A_J\), or is zero. It therefore has
nonnegative Gauss valuation. The reductions of the columns of \(H\) are independent over
\(\kappa(t)\).

For each column choose a polynomial common denominator and scale it to Gauss value zero.
Multiplying the column by this denominator gives a vector in \(V[t]^n\): the product is
polynomial and each entry has nonnegative Gauss valuation. Its residue is the
corresponding residue column of \(H\) multiplied by a nonzero polynomial. Thus these
\(r\) polynomial vectors lie in \(N_U\) and have independent residues over
\(\kappa(t)\).

Let \[S=\operatorname{image}\bigl(N_U\longrightarrow D_a(\kappa)^n\bigr).\] It is a
\(D_a(\kappa)\)-submodule, since \eqref{eq:rational-12} is surjective. The construction
proves that its generic rank is at least \(r\). It is at most \(r\): all
\((r+1)\)-minors of any lifted collection of columns vanish, and their reductions vanish
as well.

The PID \(D_a(\kappa)\) is Noetherian, so \(S\) is finite free of rank \(r\). Lift a
basis of \(S\) to columns of \(N_U\), obtaining a matrix \(B\). The columns of \(B\) are
rationally independent, since their reductions are; hence they are a \(K(t)\)-basis of
\(U\).

We will use that the reduced columns generate the image \(S\) over
\(D_a(\kappa)\), even if \(S\) is a proper submodule of its saturation.

\subsubsection{Coordinates are Gauss integral}\label{sec:rational-3-2}

For \(f=Bc\in N_U\), suppose some coordinate of \(c\in K(t)^r\) has negative Gauss
value. Choose a coordinate \(h\) of minimum value. Then \(c/h\) is Gauss integral and
has a nonzero residue, while every entry of \(f/h\) has positive Gauss value. Reducing
\[f/h=B(c/h)\] in the Gauss residue field \(\kappa(t)\) contradicts independence of the
residue columns of \(B\). Therefore \begin{equation}
\nu_G(c_j)\ge0\quad\text{for all }j.
\label{eq:rational-16}
\end{equation}

To prove \(c_j\in\mathscr B_a\), we still need to control the denominators.

\subsubsection{Full rank at every complex point above the residue
interval}\label{sec:rational-3-3}

Let \(\lambda\in K(i)\) be integral, with real residue \(\alpha\in I_a(\kappa)\). The
denominators of \(B\) are units at \(\lambda\), since their reductions are nonzero at
\(\alpha\).

Suppose \(B(\lambda)\eta=0\) for a nonzero \(\eta\in K(i)^r\). Divide \(\eta\) by a
component of minimum valuation. Its components then belong to \(V_{\mathbb C}\), and its
residue is nonzero.

Choose a common denominator \(Q\in V[t]\) for \(B\), with \(\bar Q\) nonvanishing on the
residue interval, and put \(P=QB\). The polynomial vector \(P\eta\) vanishes at
\(\lambda\). Synthetic division by \(t-\lambda\) produces a polynomial vector with
coefficients in \(V_{\mathbb C}\), since both the input coefficients and \(\lambda\)
are integral. Hence
\[v=\frac{B\eta}{t-\lambda}
=\frac{(P\eta)/(t-\lambda)}{Q}\] has real and imaginary parts in \(\mathscr B_a^n\).

Since \(B\) is real rational and the real and imaginary parts of
\(\eta/(t-\lambda)\) belong to \(K(t)^r\), both parts of \(v\) also lie
in \(U\), hence in \(N_U\).

Since \(\bar B\) is a basis of the entire image \(S\), there exist
\(d,e\in D_a(\kappa)^r\) with \[\bar v=\bar B(d+ie).\] Reduction of
\((t-\lambda)v=B\eta\), followed by independence over \(\kappa(i)(t)\), gives
\begin{equation}
(t-\alpha)(d+ie)=\bar\eta.
\label{eq:rational-17}
\end{equation} Some component of the real or imaginary part of \(\bar\eta\) is a nonzero
constant. The corresponding coordinate of \(d\) or \(e\) would have a pole at
\(\alpha\), contradicting its membership in \(D_a(\kappa)\).

Thus \(B(\lambda)\) has full column rank even above \(\alpha=\pm a\).
The reduced matrix \(\bar B(\alpha)\) may still lose rank.

\subsubsection{Coordinate poles are impossible}\label{sec:rational-3-4}

For \(f=Bc\in N_U\), both \(f\) and \(B\) are regular at every \(\lambda\) considered in
Section~\ref{sec:rational-3-3}. If any coordinate of \(c\) had a pole there, let \(k>0\)
be the maximum pole order. The vector \[u=(t-\lambda)^k c\] is regular at \(\lambda\)
and has a nonzero value there. Evaluating \[(t-\lambda)^k f=Bu\] at \(\lambda\)
contradicts full column rank of \(B(\lambda)\).

Now write a nonzero coordinate in reduced form \(c_j=p/q\), and scale \(p,q\) together
so that \(\nu_G(q)=0\). If \(\bar q\) had a real root in \(I_a(\kappa)\), the root
reduction fact \eqref{eq:rational-8} would give an integral root \(\lambda\) above it.
Coprimality of \(p,q\), which persists over \(K(i)\), would make this a pole of \(c_j\),
contradicting the preceding argument. Thus \(q\) is an allowed denominator of
\(\mathscr B_a\).

By \eqref{eq:rational-16}, \(\nu_G(p)\ge0\), so \(p\in V[t]\). Consequently
\(c_j\in\mathscr B_a\). Zero coordinates belong to this ring as well. We have proved
\begin{equation}
N_U=B\mathscr B_a^r,
\label{eq:rational-18}
\end{equation} with independence inherited from \(K(t)\). This completes the
arbitrary-rank saturation lemma.

\subsection{Rank-one poles and the exact coarsening pullback}\label{sec:rational-4}

\subsubsection{Taylor pole exclusion in valuation rank one}\label{sec:rational-4-1}

\textbf{Lemma.} If \(V\) has rank one and \(f\in K(t)\cap V[[t]]\), then \(f=P/Q\) with
\(P,Q\in V[t]\) and \(Q(0)=1\).

For nonzero \(f\), write \(f=P_0/Q_0\) with coprime \(P_0,Q_0\in K[t]\).
Regularity at zero gives
\(Q_0(0)\ne0\). Write \(f=\sum_{j\ge0}c_jt^j\), with all \(c_j\in V\).

Suppose a root \(\lambda\in K(i)\) of \(Q_0\) has positive valuation. Let
\(f_N=\sum_{j=0}^N c_jt^j\), take \(N\ge\deg P_0\), and set
\[\beta=\min_\ell\nu((Q_0)_\ell).\] The polynomial \(Q_0f_N-P_0\) has zero coefficients
through degree \(N\), by the formal identity \(Q_0f=P_0\). Every remaining coefficient
has valuation at least \(\beta\). Evaluation therefore gives \begin{equation}
\nu(P_0(\lambda))
\ge \beta+(N+1)\nu_{\mathbb C}(\lambda).
\label{eq:rational-19}
\end{equation} By rank-one cofinality the right side eventually exceeds
any finite value. Hence \(P_0(\lambda)=0\), contrary to coprimality.

All roots of \(Q_0\) consequently have nonpositive valuation. Factoring over \(K(i)\)
shows that
\[Q(t)=\frac{Q_0(t)}{Q_0(0)}
=\prod_\lambda(1-t/\lambda)\] has integral coefficients and is real, so it belongs to
\(V[t]\), with constant coefficient \(1\). Finally \(P=Qf\) is polynomial, and its
coefficients are finite convolutions of integral coefficients. Thus \(P\in V[t]\).

\subsubsection{\texorpdfstring{Equality \(\mathscr I_a=\mathscr B_a\) in rank
one}{Equality of the two interval rings in rank one}}\label{sec:rational-4-2}

Only the forward inclusion remains after \eqref{eq:rational-14}. Take
\(f\in\mathscr I_a\), with reduced denominator normalized to Gauss value zero. If its
reduction had a real root \(\alpha\in I_a(\kappa)\), \eqref{eq:rational-8} would supply
an integral root \[\lambda=A+iB,\qquad \bar A=\alpha,\quad \bar B=0.\]

If \(-a<\alpha<a\), then the strict residue inequalities force \(A\in I_a(K)\). If
\(B=0\), \(f\) has a pole in the interval, contrary to regularity. Otherwise
\(\nu(B)>0\). The Taylor series of \(f(A+u)\) has coefficients \(f^{(j)}(A)/j!\in V\),
while its reduced denominator has the positive-valuation root \(iB\).
Section~\ref{sec:rational-4-1} excludes this.

If \(\alpha=\pm a\), expand at the endpoint \(e\in\{-a,a\}\) with
\(\bar e=\alpha\). The translated root \(\lambda-e\) is either zero,
contradicting regularity, or of
positive valuation, contradicting Section~\ref{sec:rational-4-1}.
This excludes both nonreal poles and real poles infinitesimally outside
the interval.

Thus the normalized denominator \(q\) belongs to the multiplicative set defining
\(\mathscr B_a\). To see that its corresponding polynomial numerator \(p=qf\) has
coefficients in \(V\), evaluate \(p\) at \(\deg p+1\) distinct fixed real nodes in
\([-a,a]\). Each value is in \(V\). The inverse Vandermonde matrix has real
entries, hence entries in \(V\), so all coefficients of \(p\) belong to \(V\).
The zero numerator is already integral. Therefore \begin{equation}
\mathscr I_a(K,V)=\mathscr B_a(K,V)
\quad\text{in rank one}.
\label{eq:rational-20}
\end{equation}

\subsubsection{Maxima commute with coarsening reduction}\label{sec:rational-4-3}

Let \(V_w,K_0,V_0\) be as in Section~\ref{sec:rational-1-4}. For
\(f\in\mathscr B_a(K,V_w)\), every derivative is represented with a denominator
nonvanishing on the closed residue interval. Differentiation and evaluation therefore
commute with reduction.

The map \(I_a(K)\to I_a(K_0)\) is onto. Strict inequalities lift,
so any integral lift of an interior point lies in the interval.
For the endpoints use \(\pm a\).

Choose a point where \(f^{(j)}\) attains its maximum absolute value in \(I_a(K)\).
Reducing this absolute value gives
\[\overline{\mu_j(f)}\le \mu_j(\bar f).\] Conversely, choose a point where
\(\bar f^{(j)}\) attains its maximum absolute value, lift it into \(I_a(K)\), and
compare the resulting absolute value with \(\mu_j(f)\).
Reduction gives the reverse inequality. Hence \begin{equation}
\overline{\mu_j(f)}=\mu_j(\bar f)\quad(j\ge0).
\label{eq:rational-21}
\end{equation}

Since \(V\subset V_w\), any element of \(\mathscr I_a(K,V)\) belongs to
\(\mathscr I_a(K,V_w)=\mathscr B_a(K,V_w)\). Combining \eqref{eq:rational-9},
\eqref{eq:rational-20}, and \eqref{eq:rational-21} proves the exact identity
\begin{equation}
\mathscr I_a(K,V)
=\{f\in\mathscr B_a(K,V_w):
             \bar f\in\mathscr I_a(K_0,V_0)\}.
\label{eq:rational-22}
\end{equation}

\subsection{Integral adjustment of a regular lattice}\label{sec:rational-5}

\textbf{Lemma.} Put \(D=D_a(K)\) and \(\mathscr I=\mathscr I_a(K,V)\). Let
\(\Lambda\subset D^r\) be a full finitely generated lattice. Then there is a matrix
\[D_\Lambda\in\operatorname{Mat}_r(V[t])\] with nonzero determinant such that
\begin{equation}
\Lambda=D_\Lambda D^r,\qquad
\Lambda\cap\mathscr I^r=D_\Lambda\mathscr I^r.
\label{eq:rational-23}
\end{equation} For \(r=0\) use empty matrices.

A full lattice has finite colength. For a \(D\)-basis matrix \(A\), the
adjugate identity gives \((\det A)D^r\subset\Lambda\). Up to a unit,
\(\det A\) is a finite product of powers of \(t-\alpha\), \(\alpha\in I_a(K)\). Thus
\(D^r/\Lambda\) is finite dimensional over \(K\). Denote this dimension by
\(\ell(\Lambda)\).

If \(\Lambda\ne D^r\), the determinant of a basis matrix is a nonunit and has a zero
\(\alpha\in I_a(K)\).
The value space \[E=\{f(\alpha):f\in\Lambda\}\subset K^r\] is proper. Let \(\Pi\) be
the orthogonal projection onto \(E\) for the standard positive definite inner product.
Gram--Schmidt over a real-closed field supplies this projection. Orthogonal decomposition
shows that its operator norm is at most \(1\); in particular its entries, and those of
\(I-\Pi\), have absolute value at most \(1\). They belong to \(V\).

Since \(|\alpha|\le a\), we also have \(\alpha\in V\). Define \begin{equation}
G(t)=\Pi+(t-\alpha)(I-\Pi)\in\operatorname{Mat}_r(V[t]).
\label{eq:rational-24}
\end{equation} Its rational inverse is \[G^{-1}=\Pi+(t-\alpha)^{-1}(I-\Pi).\] For
\(f\in\Lambda\), the complementary component \((I-\Pi)f\) vanishes at \(\alpha\), so
\(G^{-1}f\in D^r\). Thus \[\Lambda_1=G^{-1}\Lambda\subset D^r\] is again a full finitely
generated lattice.

For \(f\in\Lambda\cap\mathscr I^r\), the constant projection preserves integrality, and
\eqref{eq:rational-15} shows that the divided complementary component also belongs to
\(\mathscr I^r\). Conversely multiplication by the polynomial matrix \(G\) preserves
\(\mathscr I^r\). Therefore \begin{equation}
\Lambda\cap\mathscr I^r
=G(\Lambda_1\cap\mathscr I^r).
\label{eq:rational-25}
\end{equation}

Let \(c=r-\dim E>0\). In constant orthonormal coordinates \(G\) is
\(\operatorname{diag}(I_{r-c},(t-\alpha)I_c)\), so \[\dim_K(D^r/GD^r)=c.\] The exact
sequence from \(\Lambda=G\Lambda_1\subset GD^r\subset D^r\) gives \begin{equation}
\ell(\Lambda)=c+\ell(\Lambda_1).
\label{eq:rational-26}
\end{equation} The colength decreases at each step, so the transformed
lattice eventually equals \(D^r\). Multiplying the successive matrices
\(G\) in order gives \(D_\Lambda\) in \eqref{eq:rational-23}. This
allows repeated roots and noncommuting projections.

\subsection{Finite-valuation-rank integral saturation}\label{sec:rational-6}

\subsubsection{From an integral basis to a regular basis}\label{sec:rational-6-1}

Suppose \(C\) is a rational basis of \(U\) satisfying \begin{equation}
U\cap\mathscr I_a(K,V)^n=C\mathscr I_a(K,V)^r.
\label{eq:rational-27}
\end{equation} Then \(C(\alpha)\) has rank \(r\) for every \(\alpha\in I_a(K)\).

Otherwise, choose a nonzero constant \(\eta\in\ker C(\alpha)\).
Dividing by an entry of maximum absolute value gives entries in \(V\),
one equal to \(1\). The vector \(C\eta\) is integral and vanishes at
\(\alpha\). By \eqref{eq:rational-15}, \[C\eta/(t-\alpha)\in U\cap\mathscr I_a^n.\] Its
unique rational coordinates in the basis \(C\) are \(\eta/(t-\alpha)\), one of which
has a pole at \(\alpha\). This contradicts \eqref{eq:rational-27}.

It follows from \eqref{eq:rational-11} that the maximal minors of \(C\) generate the
unit ideal of \(D_a(K)\). Bézout combinations of these minors, together with the
corresponding adjugate matrices, give a left inverse \begin{equation}
H C=I_r,\qquad H\in\operatorname{Mat}_{r\times n}(D_a(K)).
\label{eq:rational-28}
\end{equation} Indeed, if \(S_J\) selects rows \(J\), then
\(\operatorname{adj}(C_J)S_J C=\det(C_J)I_r\).
Take the Bézout combination of these identities.

If \(u\in U\cap D_a(K)^n\), its rational coordinates in \(C\) are \(Hu\in D_a(K)^r\).
Therefore \begin{equation}
C D_a(K)^r=U\cap D_a(K)^n.
\label{eq:rational-29}
\end{equation}

\subsubsection{Induction on the valuation rank}\label{sec:rational-6-2}

\textbf{Lemma.} If \(V\) has finite rank, then for every rational \(r\)-dimensional subspace
\(U\subset K(t)^n\), \[U\cap\mathscr I_a(K,V)^n\] is free of rank \(r\), with a rational
basis of \(U\).

For rank zero, \(V=K\) and \(\mathscr I_a=D_a(K)\); use PID algebra. For rank one, use
\eqref{eq:rational-20} and Section~\ref{sec:rational-3}.

Suppose now that the rank is \(h>1\), and coarsen as in Section~\ref{sec:rational-1-4}.
Abbreviate \[\mathscr B_w=\mathscr B_a(K,V_w),\quad
D_0=D_a(K_0),\quad
\mathscr I_0=\mathscr I_a(K_0,V_0).\] Section~\ref{sec:rational-3} supplies a basis
\(B\) of \(U\cap\mathscr B_w^n\), whose reduction is a basis of its image
\[\mathcal L=\bar B D_0^r\subset D_0^n.\] Its rational span \(U_0\subset K_0(t)^n\) has
dimension \(r\).

By induction, choose a rational basis \(C_0\) with \begin{equation}
U_0\cap\mathscr I_0^n=C_0\mathscr I_0^r.
\label{eq:rational-30}
\end{equation} By Section~\ref{sec:rational-6-1}, \(C_0\) has full column rank at every
point of the entire residue interval, and \begin{equation}
C_0D_0^r=U_0\cap D_0^n.
\label{eq:rational-31}
\end{equation}

Pull \(\mathcal L\) back through \(C_0\): \[\Lambda=\{d\in D_0^r:C_0d\in\mathcal L\}.\]
It is a full finitely generated lattice, since \(\mathcal L\) has basis \(\bar B\), and
\eqref{eq:rational-31} supplies regular coordinates. Section~\ref{sec:rational-5}, over
\((K_0,V_0)\), gives \[\Lambda=D_\Lambda D_0^r,\qquad
\Lambda\cap\mathscr I_0^r=D_\Lambda\mathscr I_0^r,
\quad D_\Lambda\in\operatorname{Mat}_r(V_0[t]).\] Using \eqref{eq:rational-30} for the
integral coordinates, we obtain \begin{equation}
\mathcal L\cap\mathscr I_0^n
=C_0D_\Lambda\mathscr I_0^r.
\label{eq:rational-32}
\end{equation}

The matrices \(\bar B\) and \(C_0D_\Lambda\) are both \(D_0\)-bases of \(\mathcal L\),
so \[\bar B T=C_0D_\Lambda
\quad\text{for some }T\in\operatorname{GL}_r(D_0).\] Lift the finitely many rational
entries of \(T\) using \eqref{eq:rational-12} to obtain \(\widetilde T\) over
\(\mathscr B_w\). Property \eqref{eq:rational-13}, applied to its determinant, proves
\begin{equation}
\widetilde T\in\operatorname{GL}_r(\mathscr B_w).
\label{eq:rational-33}
\end{equation}

Thus \(B'=B\widetilde T\) remains a basis over \(\mathscr B_w\). Its
reduction \(C_0D_\Lambda\) has entries in \(\mathscr I_0\), so
\eqref{eq:rational-22} puts every entry of \(B'\) in \(\mathscr I_a(K,V)\).

For \(f\in U\cap\mathscr I_a(K,V)^n\), its unique coarsening coordinates satisfy
\[f=B'c,\qquad c\in\mathscr B_w^r.\] Reduction gives
\(\bar f\in\mathcal L\cap\mathscr I_0^n\). Equation \eqref{eq:rational-32}, together with
the rational independence of \(C_0D_\Lambda\), forces \[\bar c\in\mathscr I_0^r.\] Applying
\eqref{eq:rational-22} to the coordinates proves \(c\in\mathscr I_a(K,V)^r\). The
reverse inclusion follows from ring closure. Hence \(B'\) is the desired integral basis,
completing the induction.

\subsection{The column lattice and pointwise images}\label{sec:rational-7}

\textbf{Valued factorization theorem.} If \(V\) has finite rank and \(M\) is a matrix
over \(\mathscr I=\mathscr I_a(K,V)\) of generic rank \(r\), then \[M=CL\] with factors
over \(\mathscr I\) of sizes \(b\)-by-\(r\) and \(r\)-by-\(q\), satisfying the
pointwise image equality in \eqref{eq:rational-2} at every \(t\in I_a(K)\).

For \(r=0\), \(M=0\) and empty factors suffice. Otherwise put
\[U=\operatorname{Ran}_{K(t)}M.\]
Sections~\ref{sec:rational-6-1}--\ref{sec:rational-6-2} give a basis \(C_{\rm sat}\)
with \begin{equation}
U\cap\mathscr I^b=C_{\rm sat}\mathscr I^r,\qquad
U\cap D_a(K)^b=C_{\rm sat}D_a(K)^r.
\label{eq:rational-34}
\end{equation}

Consider the regular column module
\begin{equation}
\mathcal L_M=M D_a(K)^q.
\label{eq:rational-35}
\end{equation} It is a finitely generated full lattice in the second module of
\eqref{eq:rational-34}. Its pullback \(\Lambda\subset D_a(K)^r\) is therefore a full
finite-colength lattice. Section~\ref{sec:rational-5} and the first equality of
\eqref{eq:rational-34} give \begin{equation}
\mathcal L_M\cap\mathscr I^b
=C_{\rm sat}D_\Lambda\mathscr I^r.
\label{eq:rational-36}
\end{equation} Set \(C=C_{\rm sat}D_\Lambda\). Since each column of
\(M\) lies in the left side of \eqref{eq:rational-36}, we have
\(M=CL\) with \(L\) over \(\mathscr I\). Conversely,
\(\mathcal L_M=C D_a(K)^r\), so
\begin{equation}
C=MW,\qquad W\in\operatorname{Mat}_{q\times r}(D_a(K)).
\label{eq:rational-37}
\end{equation} Evaluating both factorizations gives image equality
at every point, including rank drops and endpoints.

For example, if \(M(t)=\operatorname{diag}(t,1)\), the saturation
has basis \(I_2\), whose image at zero is too large. The column module
\eqref{eq:rational-35} retains the factor \(t\). Only regularity of \(W\)
enters the image argument.

\subsection{Uniform bounds by ultraproduct transfer}\label{sec:rational-8}

The case \(r=0\) has \(M=0\), and we may take empty factors, \(s=E=0\), \(K_*=1\).
Assume \(r>0\).

Suppose the real theorem fails. For every positive integer \(n\), choose
\(F_n\) violating the conclusion with \(s=E=K_*=n\).
Its generic rank is positive, so \(B_n=\|F_n\|_n>0\).
Set \(M_n=F_n/B_n\). Then
\begin{equation}
\|M_n\|_n=1,
\label{eq:rational-38}
\end{equation} and \(M_n\) has the same degrees and generic rank as
\(F_n\). If \(M_n=C_1L_1\) had admissible factors of degree at most
\(n\) with norm sum at most \(n\), then
\[C=\sqrt{B_n}\,C_1,\qquad L=\sqrt{B_n}\,L_1\]
would factor \(F_n\) with the same degrees and images and with norm
sum at most \(n\sqrt{B_n}\), a contradiction.

For every entry of each normalized input, choose a reduced numerator and denominator,
pad both coefficient lists to degree \(D\), and use \(0/1\) for zero entries. The denominators have no zeros on the
closed interval. This gives \(p=2bq(D+1)\) coefficient sequences.

Let \(\mathbb F=\mathbb R^{\mathbb N}/\mathcal U\), for a nonprincipal ultrafilter. It
is real closed by Łoś's theorem. The ultraproduct coefficient lists
define an ordinary finite-degree rational matrix \(M\) over \(\mathbb F\). Let
\(K\subset\mathbb F\) be the real closure of the field generated over the diagonal
\(\mathbb R\) by precisely those finitely many coefficient elements.

Regularity and generic rank are first-order conditions. Each denominator
must be nonzero throughout the interval. After clearing denominators,
all \((r+1)\)-minors must vanish identically and at least one \(r\)-minor
must be nonzero. These conditions hold over \(\mathbb F\) and \(K\).

For fixed \(j\) and \(n\geq j\), \eqref{eq:rational-38} bounds the
absolute value of each entry's \(j\)-th derivative by \(1\).
This first-order inequality transfers to \(I_a(K)\). By
Section~\ref{sec:rational-2-2}, the maximum and a maximizing point
already exist in \(K\). Thus the same real-closed field suffices for
every derivative order.

Set \[V=K\cap\mathcal O_{\mathbb F}.\] Section~\ref{sec:rational-1-5} proves that \(V\)
has finite valuation rank at most \(p\), and all fixed derivative maxima of the entries
of \(M\) lie in \(V\). Thus \(M\) is a matrix over \(\mathscr I_a(K,V)\).

Section~\ref{sec:rational-7} supplies rational factors \(C,L\) over this ring, of width
\(r\), with pointwise image equality on \(I_a(K)\). Their entries have an ordinary
finite degree bound \(E_0\). For the finitely many entries and orders through
\(m\), all derivative maxima belong to \(V\), hence are bounded by ordinary
integers. A single sufficiently large positive integer \(H\) therefore bounds the sum of
the two Frobenius norms: \begin{equation}
\|C\|_m+\|L\|_m\le H.
\label{eq:rational-39}
\end{equation}

For fixed \(E_0,H,m\), the existence of the factors is a single
first-order assertion about the input coefficient lists.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Existentially quantify numerator and denominator coefficient lists of degree at most
  \(E_0\) for every entry of \(C,L\).
\item
  Require all output denominators to be nonzero throughout the closed interval.
\item
  Require \(M(t)=C(t)L(t)\) there.
\item
  For each column \(\nu\) of \(C\), require \begin{equation}
  \forall t\in I_a\ \exists z_\nu\in K^q:
  M(t)z_\nu=C(t)e_\nu.
  \label{eq:rational-40}
  \end{equation} This gives \(\operatorname{Ran}C(t)\subseteq\operatorname{Ran}M(t)\);
  the product identity gives the other inclusion.
\item
  Quantify \(u,v\ge0\) with \(u+v\le H\), and for each \(0\le j\le m\) require, for all
  \(t\in I_a\), \begin{equation}
  \sum_{\mu,\nu}(C_{\mu\nu}^{(j)}(t))^2\le u^2,\qquad
  \sum_{\mu,\nu}(L_{\mu\nu}^{(j)}(t))^2\le v^2.
  \label{eq:rational-41}
  \end{equation}
\end{enumerate}

For fixed degrees and orders the derivatives are rational expressions
in finitely many coefficients. With the denominator conditions above,
all requirements are expressible in the language of ordered fields.
In particular, \eqref{eq:rational-40} avoids quantifying over the
auxiliary matrix \(W\) in \eqref{eq:rational-37}.

The inclusion \(K\subset\mathbb F\) is elementary by model-completeness of real-closed
fields. The formula just described therefore holds in \(\mathbb F\).
Łoś's theorem gives a \(\mathcal U\)-large set of indices for which the
real matrix \(M_n\) has such factors of degree at most \(E_0\) and norm sum at most \(H\).
Intersecting this set with the cofinite set \(n>\max(E_0,H)\) contradicts the defining
failure of \(M_n\).

This proves \eqref{eq:rational-2}--\eqref{eq:rational-3} with uniform
\(s,E,K_*\). Since the norms increase with the order, we may take
\(s\geq m\).

\section{Smooth image factors in one base variable}\label{sec:smooth}

\setcounter{equation}{0}
\renewcommand{\theequation}{S.\arabic{equation}}
\renewcommand{\theHequation}{S.\arabic{equation}}

\subsection*{Spaces, norms, and statements}\label{smooth-setup-1}

For a real Hilbert space \(H\), possibly nonseparable or zero, put
\[\mathscr H_d(H)=\operatorname{HS}(H,\mathbb R^d).\] If \(e_1,\ldots,e_d\) is the
standard output basis, then \begin{equation}
\|T\|_{\mathrm{HS}}^2=\sum_{i=1}^d\|T^*e_i\|_H^2.
\label{eq:smooth-1}
\end{equation} Thus \(\mathscr H_d(H)\) is isometric to \(H^d\) and
in particular is complete.

For a Banach-valued field on a compact or open interval \(I\), we use \begin{equation}
\|F\|_{j,I}=\max_{0\leq a\leq j}\sup_{t\in I}\|F^{(a)}(t)\|.
\label{eq:smooth-2}
\end{equation} The pointwise norm is the Hilbert--Schmidt norm for inputs and right
factors, and the Frobenius norm for finite left matrices. For pairs we use
\(\|(C,L)\|=\|C\|_{\mathrm F}+\|L\|_{\mathrm{HS}}\). The sum of the two
\(C^j\) norms is at most twice the \(C^j\) norm of the pair.

The elementary estimates used throughout are \begin{equation}
\|AB\|_{\mathrm{HS}}\leq\|A\|_{\mathrm{op}}\|B\|_{\mathrm{HS}},
\qquad
\|BK\|_{\mathrm{HS}}\leq\|B\|_{\mathrm{HS}}\|K\|_{\mathrm{op}},
\label{eq:smooth-3}
\end{equation} together with the product rule. We estimate the identity
on an infinite-dimensional space in operator norm.

An image-respecting factorization of \(X\) is a pair of factors satisfying
\begin{equation}
X=CL,\qquad \operatorname{Ran}C(t)\subseteq\operatorname{Ran}X(t)
\label{eq:smooth-4}
\end{equation} at every point of the factor domain. In particular, \(C(t)=0\)
whenever \(X(t)=0\).

For norm-smooth \(X:(-2,2)\to\mathscr H_d(H)\), define the relatively closed set
\begin{equation}
E_X=\{t:X^{(a)}(t)=0\text{ for every }a\geq0\}.
\label{eq:smooth-5}
\end{equation} This set omits the zeros of finite order.

Write \(P(d,r)\) for Theorem~\ref{thm:image-factors} in dimension \(d\)
with rank bound \(r\). For each \(m\geq0\) we seek smooth factors of
width \(W_r\) on \(U_*\) satisfying \eqref{eq:smooth-4}, flat on
\(E_X\cap U_*\), with
\begin{equation}
\|C\|_{m,[-1,1]}+\|L\|_{m,[-1,1]}
\leq A(d,r,m)\sqrt{\|X\|_{R(d,r,m),[-7/4,7/4]}}.
\label{eq:smooth-6}
\end{equation} Only the choice of factors and the estimate may depend
on \(m\).

The local step is the finite-type assertion \(\mathrm{FT}(d,r,N)\).
Given integers \(M\geq1\), \(D\geq0\) and \(c>0\), there exist an
integer \(s\geq0\), a radius \(\delta\in(0,1)\) and a finite bound \(B\)
with the following property. For any real Hilbert space \(H\), let
\(T:(-1,1)\to\mathscr H_d(H)\) be smooth of rank at most \(r\).
If
\begin{equation}
\|T\|_{s,(-1,1)}\leq1,\qquad
\max_{0\leq a\leq D}\|T^{(a)}(0)\|_{\mathrm{HS}}\geq c
\label{eq:smooth-7}
\end{equation} then \(T\) admits smooth image-respecting factors of
width \(N\) on \((-\delta,\delta)\) whose \(C^M\) norms sum to at most
\(B\). We impose flatness on the factors only in \(P(d,r)\).

\subsection*{Input theorems}\label{smooth-setup-2}

\textbf{Rational factorization.} Section~\ref{sec:rational} gives
regular rational factors of width equal to the generic rank and
preserving the image at each point. For fixed matrix sizes, degree
bound, closed interval, generic rank and output order, it gives a
uniform degree bound and the square-root estimate \eqref{eq:rational-3}
with finite input order.

\textbf{Scalar division.} If the real scalar smooth germ \(f(u,t)\),
with \(u\) finite-dimensional, has exact finite \(t\)-order \(k\) at \((0,0)\), then
every real scalar smooth germ \(g\) can be written as \begin{equation}
g=fq+\sum_{\nu<k}r_\nu(u)t^\nu
\label{eq:smooth-8}
\end{equation} with smooth germs \(q,r_\nu\).

We derive division on a common box for Banach-valued dividends from
\eqref{eq:smooth-8} and prove the finite-order estimates separately.

\subsection*{Fixed domains}\label{smooth-setup-3}

The following nested intervals are independent of \(X,H,m\).
\[
\begin{array}{rl}
(-2,2) & \text{domain of }X\\
Q=[-7/4,7/4] & \text{input norm}\\
J=(-3/2,3/2) & \text{finite-order factors}\\
K_2=[-11/8,11/8] & \text{uniform bounds and Taylor estimates}\\
K_1=[-5/4,5/4] & \text{shell estimates}\\
U_*=(-9/8,9/8) & \text{smooth factors}\\
K=[-1,1] & \text{output norm}
\end{array}
\]

\subsection*{Dependencies and derivative orders}\label{smooth-setup-4}

We induct on \(r\) simultaneously for all \(d\geq r\). Rank zero
requires only empty factors. In the induction step, the two division
lemmas and a compactness argument reduce the finite-type assertion to
\(P(d-1,r-1)\) and rational factorization. This gives local factors
of width \(N_r=1+W_{r-1}\).

For each \(j\geq0\), we glue these local factors in two groups and use
a third group near zeros of high finite order. The resulting pair of
width \(3N_r\) is \(C^j\), smooth off \(E_X\), with zero \(j\)-jets
on \(E_X\). Alternating two such groups of \(3N_r\) columns on shells
approaching \(E_X\) gives smooth factors of width \(6N_r\), flat on
\(E_X\).
The outer shell uses order \(m+1\). On the inner shells we use orders
\(m+1+\ell\) for \(\ell\geq1\), choosing the radii to retain the outer
estimate.

Write \(s_{\mathrm{FT}}(d,r;M,D,c)\) for an admissible finite-type
input order. The finite-order construction uses
\begin{equation}
s_j(d,r)=
\max\left\{2(j+1),\
s_{\mathrm{FT}}\left(d,r;j+1,2j+1,B_{j+1}^{-1}\right)\right\},
\qquad B_M=3\cdot8^{2M}.
\label{eq:smooth-9}
\end{equation} For \(r\geq1\) we take
\begin{equation}
R(d,r,m)=s_{m+1}(d,r).
\label{eq:smooth-10}
\end{equation} The compactness argument gives existence of
\(s_{\mathrm{FT}}\) without an effective formula.

The order of choices matters when the limiting pivot has order
\(k\geq1\). Put \(n=W_{r-1}\) and fix the scale \(b_0>0\).
On \([-b_0,b_0]\) the auxiliary rational matrix has \(d+n\) rows,
\((n+1)(k+1)\) columns, generic rank \(n+1\) and numerator and
denominator degrees at most \(2k\) and \(k\), respectively.
For output order \(M\), Section~\ref{sec:rational} therefore supplies
an input order \(s_*\geq M\) before we choose the lower-rank factors.
We ask for those factors at order \(q_{\mathrm{low}}=s_*+k\),
which requires input order \(R(d-1,r-1,q_{\mathrm{low}})\).
Monic division costs \(k\) derivatives, leaving \(s_*\) for the
rational estimate and hence \(M\) for reconstruction.

\subsection{Banach-valued division on a common box}\label{sec:smooth-1}

Let \(f(u,t)\) satisfy the scalar hypotheses of \eqref{eq:smooth-8} and
let \(g\) be a smooth function with values in a real Banach space \(B\),
both defined near \((0,0)\). We allow \(u\in\mathbb R^p\), although
the application needs only one parameter. To divide the Fourier series
of \(g\) term by term, we first find one box on which every scalar mode
admits division.

Choose an initial product box whose closure lies in that neighborhood and in a
coordinate chart of \(\mathbb T^{p+1}\). Choose smaller product boxes
\[\Omega_n=U_n\times I_n,\qquad
\overline{\Omega_{n+1}}\subset\Omega_n,\] shrinking to \((0,0)\). Put
\(\mathcal G=C^\infty(\mathbb T^{p+1};\mathbb R)\), with its usual separable Fréchet
topology.

For each \(n\), let \(\mathcal E_n\) consist of tuples \[(a,q,r_0,\ldots,r_{k-1})
\in\mathcal G\times C^\infty(\Omega_n;\mathbb R)
       \times C^\infty(U_n;\mathbb R)^k\] satisfying
\begin{equation}
a(u,t)=f(u,t)q(u,t)+\sum_{\nu<k}r_\nu(u)t^\nu
\quad\text{on }\Omega_n.
\label{eq:smooth-11}
\end{equation} Restriction, multiplication by the fixed smooth \(f\), and the finite
polynomial sum are continuous between the indicated Fréchet spaces. Consequently
\(\mathcal E_n\) is a closed subspace of a separable Fréchet space, and hence is itself
a Polish Fréchet space.

The projection \(\pi_n:\mathcal E_n\to\mathcal G\) onto \(a\) is
continuous and linear. For each \(a\in\mathcal G\), scalar germ division
gives \eqref{eq:smooth-11} on some \(\Omega_n\). Thus
\begin{equation}
\mathcal G=\bigcup_{n\geq1}\pi_n(\mathcal E_n).
\label{eq:smooth-12}
\end{equation} Each image is analytic in the Polish space \(\mathcal G\),
so it has the Baire property. By Baire's theorem one image is
nonmeagre. By Pettis's theorem its difference set contains a
neighborhood of zero. This difference set equals the image itself,
and every open vector subspace is the whole space. Thus for some
fixed \(n\),
\begin{equation}
\pi_n:\mathcal E_n\longrightarrow\mathcal G
\quad\text{is surjective.}
\label{eq:smooth-13}
\end{equation}

Choose an increasing defining sequence \(p_N\) of seminorms on \(\mathcal E_n\),
including the quotient and remainder derivatives on compact exhaustions of
\(\Omega_n,U_n\). By the Fréchet open mapping theorem, for each \(N\)
there are an integer \(a_N\) and \(A_N<\infty\) such that any nonzero
\(a\in\mathcal G\) has a lift
\(e\in\mathcal E_n\) with \begin{equation}
\pi_ne=a,\qquad p_N(e)\leq A_N\|a\|_{C^{a_N}(\mathbb T^{p+1})}.
\label{eq:smooth-14}
\end{equation} Indeed, \(\pi_n(\{p_N<1\})\) contains a \(C^{a_N}\) ball
of some radius \(\varepsilon>0\). Scale \(a\) to norm
\(\varepsilon/2\), lift it and scale back. The lift may depend on \(N\).

Localize \(g\) with a smooth cutoff equal to one on a neighborhood of
\(\overline{\Omega_n}\), and periodize in the torus chart. Call the resulting smooth
\(B\)-valued periodic function \(\widetilde g\). Its real Fourier expansion can be
enumerated as \begin{equation}
\widetilde g=\sum_{\mu\geq0}\phi_\mu z_\mu.
\label{eq:smooth-15}
\end{equation} The \(\phi_\mu\) are fixed real sine/cosine modes, including the constant
mode. With a frequency-ordered enumeration, every fixed smooth seminorm of \(\phi_\mu\)
grows at most polynomially in \(1+\mu\), and \begin{equation}
\|z_\mu\|_B\leq C_L(1+\mu)^{-L}\quad\text{for every }L.
\label{eq:smooth-16}
\end{equation} The coefficients are Bochner integrals, since the image of
\(\widetilde g\) is compact and hence separable. Integration by parts
gives \eqref{eq:smooth-16} in norm, so the series and all its
derivatives converge absolutely. Scalar Fourier uniqueness applied to
continuous linear functionals identifies the sum with \(\widetilde g\).

For each \(N\), \eqref{eq:smooth-14} and the polynomial growth of the mode seminorms
give, with suitable constants independent of the mode, a lift of \(\phi_\mu\) with
\begin{equation}
p_N(e)\leq A'_N(1+\mu)^{b_N}.
\label{eq:smooth-17}
\end{equation} By \eqref{eq:smooth-16}, choose strictly increasing integer thresholds
\(v_N\geq N\) so that \begin{equation}
\|z_\mu\|_B A'_N(1+\mu)^{b_N}\leq(1+\mu)^{-2}
\quad(\mu\geq v_N).
\label{eq:smooth-18}
\end{equation} For \(\mu\geq v_1\), set \(N(\mu)=\max\{N:v_N\leq\mu\}\) and choose a
lift \(e_\mu\) satisfying \eqref{eq:smooth-17} for \(N(\mu)\). Choose arbitrary
individual lifts for the finitely many earlier modes.

Fix \(N_0\). For sufficiently large \(\mu\) we have \(N(\mu)\geq N_0\), and then
monotonicity of the seminorms and \eqref{eq:smooth-18} give \begin{equation}
\|z_\mu\|_B p_{N_0}(e_\mu)\leq(1+\mu)^{-2}.
\label{eq:smooth-19}
\end{equation} Consequently the quotient and remainder components of
\(\sum_\mu e_\mu z_\mu\) converge absolutely in every Banach-valued smooth seminorm on
the same \(\Omega_n,U_n\). Completeness gives norm-smooth
functions \(q,r_\nu\). Summing \eqref{eq:smooth-11} yields \begin{equation}
g=fq+\sum_{\nu<k}r_\nu(u)t^\nu
\quad\text{on }\Omega_n.
\label{eq:smooth-20}
\end{equation} For finitely many dividends, apply this argument to the
product of their Banach spaces.

For scalar preparation apply \eqref{eq:smooth-8} to \(t^k\).
\begin{equation}
t^k=fq+\sum_{\nu<k}r_\nu(u)t^\nu.
\label{eq:smooth-21}
\end{equation} At \(u=0\), comparing derivatives of orders below \(k\) shows
\(r_\nu(0)=0\). Writing \(f(0,t)=t^k v(t)\) with \(v(0)\ne0\) gives
\(q(0,0)=v(0)^{-1}\ne0\). On a smaller box,
\begin{equation}
f=\chi h,\qquad
\chi=q^{-1}\ne0,\qquad
h=t^k-\sum_{\nu<k}r_\nu(u)t^\nu.
\label{eq:smooth-22}
\end{equation} The lower coefficients of this monic polynomial vanish at \(u=0\).

\subsection{Uniform estimates for monic division}\label{sec:smooth-2}

Fix a compact interval \(I\), a smaller interval inside it and a root
bound. Let \(h\) be a real monic polynomial of degree \(k\) whose roots
have moduli within the bound and real parts in the smaller interval.
Let \(g\) be a smooth \(B\)-valued function on an open interval
containing \(I\). Then there exist a smooth \(q\) and a \(B\)-valued
polynomial \(r\) of degree less than \(k\) such that \begin{equation}
g=hq+r,\qquad
\|q\|_{m,I}+|r|_{\mathrm c}\leq C\|g\|_{m+k,I}.
\label{eq:smooth-23}
\end{equation} Here \(|r|_{\mathrm c}\) is the sum of the coefficient
norms. The constant depends only on the intervals, the root bound
and \(k,m\), uniformly in the target space and the root separations.

For a real factor \(t-\alpha\), set \begin{equation}
q(t)=\int_0^1g'(\alpha+s(t-\alpha))\,ds,\qquad r=g(\alpha).
\label{eq:smooth-24}
\end{equation} The segment lies in \(I\) for \(t\in I\), and \begin{equation}
\|q^{(j)}\|_{0,I}\leq \frac{1}{j+1}\|g^{(j+1)}\|_{0,I}.
\label{eq:smooth-25}
\end{equation} The same expression defines a smooth function on the surrounding
interval.

For a nonreal conjugate pair, write
\[Q(t)=(t-\alpha)^2+b^2,\qquad b>0,\quad \tau=t-\alpha.\] Let \(T\) be the Taylor
polynomial of \(g\) at \(\alpha\) through degree \(m+1\). Polynomial division gives
\(T=Qq_T+r_T\), \(\deg r_T<2\). Because the divisor is monic, the coefficients of
\(q_T,r_T\) are finite polynomial expressions in the Taylor coefficients,
\(\alpha,b^2\). Their required norms are therefore bounded in terms of
\(\|g\|_{m+2,I}\) and the fixed root bound, with no inverse power of \(b\).

For \(R=g-T\) and \(j\leq m\), Banach Taylor estimates give \begin{equation}
\|R^{(j)}(t)\|\leq C_m|\tau|^{m+2-j}\|g\|_{m+2,I}.
\label{eq:smooth-26}
\end{equation} Scaling \(\tau=bs\) in the reciprocal gives \begin{equation}
|(Q^{-1})^{(\ell)}(t)|
\leq C_\ell(|\tau|+b)^{-2-\ell}.
\label{eq:smooth-27}
\end{equation} Indeed, the derivatives of \((1+s^2)^{-1}\) decay like
\((1+|s|)^{-2-\ell}\). In the Leibniz expansion of a derivative of total order
\(j\leq m\) of \(R/Q\), a term with \(\ell\) derivatives on the reciprocal is bounded by
\begin{equation}
C|\tau|^{m+2-j+\ell}(|\tau|+b)^{-2-\ell}\|g\|_{m+2,I}
\leq C(|\tau|+b)^{m-j}\|g\|_{m+2,I}.
\label{eq:smooth-28}
\end{equation} The last exponent is nonnegative, so the fixed geometry gives a uniform
bound. Thus \[q=q_T+R/Q,\qquad r=r_T\] give a smooth solution of \eqref{eq:smooth-23}
with loss two, uniformly as \(b\to0\). At \(b=0\) use two real
divisions. We make the choice separately for each polynomial.

Factor \(h\) into real linear and irreducible quadratic factors, with multiplicity, and
divide by one factor at a time. At each step take the quotient order to
be \(m\) plus the sum of the remaining degrees. The total loss is \(k\).
The combined remainder,
\begin{equation}
r_1+h_1r_2+h_1h_2r_3+\cdots,
\label{eq:smooth-29}
\end{equation} has degree less than \(k\) and uniformly bounded coefficients, because
all factor coefficients are bounded in terms of the fixed root-modulus bound. This proves
\eqref{eq:smooth-23}. For \(k=0\), take \(q=g,r=0\).

\subsection{Compactness for varying Hilbert spaces}\label{sec:smooth-3}

\subsubsection{Isometric embeddings from Gram matrices}\label{sec:smooth-3-1}

Suppose \[T_n:(-1,1)\to\mathscr H_d(H_n)\] has eventual derivative bounds
\(\|T_n^{(j)}\|_{0,(-1,1)}\leq1\) for every fixed \(j\). Let \begin{equation}
H_n^{\mathrm{eff}}=
\overline{\operatorname{span}}\{
T_n^{(j)}(t)^*e_i:
j\geq0,\ t\in\mathbb Q\cap(-1,1),\ 1\leq i\leq d\}.
\label{eq:smooth-30}
\end{equation} This space is separable, and continuity of each row field places in it
the rows at every real point. Thus, for all \(j,t\), \begin{equation}
T_n^{(j)}(t)=T_n^{(j)}(t)P_n,
\label{eq:smooth-31}
\end{equation} where \(P_n:H_n\to H_n^{\mathrm{eff}}\) is orthogonal projection.
Restriction to this space preserves all Hilbert--Schmidt norms.

Enumerate the labels in \eqref{eq:smooth-30}, and write \(v_{n,\ell}\) for the
corresponding vectors. Each Gram entry indexed by a fixed pair of labels is eventually
bounded, so a diagonal extraction gives limits of all Gram entries. The positive
semidefinite limiting matrix has a countable Hilbert realization \(v_\ell\) in a
separable \(H_\infty\). Use the fixed ambient space
\(\mathscr H=H_\infty\oplus\ell^2\).

For the first \(q\) labels, let
\[G_{n,q}\to G_q,\qquad S_{n,q}=G_{n,q}^{1/2},\quad S_q=G_q^{1/2}.\] Finite-dimensional
positive square roots are continuous, including at singular matrices. The rule
\(S_qe_\ell\mapsto v_\ell\) is an isometry on \(\operatorname{Ran}S_q\). Extend it to an
isometric embedding \(I_q:\mathbb R^q\to\mathscr H\) by using the extra \(\ell^2\)
directions for its finite-dimensional orthogonal complement.

The assignment \begin{equation}
v_{n,\ell}\longmapsto I_qS_{n,q}e_\ell\quad(\ell\leq q)
\label{eq:smooth-32}
\end{equation} preserves the Gram matrix \(G_{n,q}\), so it is an
isometry on that finite span even if the rank drops in the limit.
It extends to \(J_{n,q}:H_n^{\mathrm{eff}}\to\mathscr H\), because
the orthogonal complement of the finite image span in \(\mathscr H\) is separable and
infinite-dimensional.

Choose increasing indices \(n_q\) such that
\(\|S_{n_q,q}-S_q\|_{\mathrm{op}}\leq2^{-q}\). With \(J_{n_q}=J_{n_q,q}\),
\begin{equation}
\|J_{n_q}v_{n_q,\ell}-v_\ell\|\leq2^{-q}\quad(q\geq\ell).
\label{eq:smooth-33}
\end{equation} Each \(J_{n_q}\) is independent of the base variable.

\subsubsection{Norm convergence and preservation of rank bounds}\label{sec:smooth-3-2}

Relabel the subsequence and define
\begin{equation}
\overline T_n=T_n|_{H_n^{\mathrm{eff}}}J_n^*:
\mathscr H\to\mathbb R^d.
\label{eq:smooth-34}
\end{equation} At rational base points, all fixed derivatives converge in
Hilbert--Schmidt norm by \eqref{eq:smooth-1} and \eqref{eq:smooth-33}. For late \(n\),
\begin{equation}
\|\overline T_n^{(j)}(t)-\overline T_n^{(j)}(s)\|_{\mathrm{HS}}\leq|t-s|.
\label{eq:smooth-35}
\end{equation} A finite rational net on each compact interval turns this into uniform
convergence of each derivative. Completeness gives continuous limit fields. Passing to
the limit in the Banach integral identity for consecutive derivatives identifies them as
the derivatives of one norm-smooth limit \(T_\infty\).

If all \(T_n\) have rank at most \(r\), so does \(T_\infty\). Otherwise
\(r+1\) vectors would have independent images at some point. Their
positive Gram determinant would stay positive for all large \(n\),
contradicting the rank bound.

If \(\overline T_n=CL\), then \begin{equation}
T_n=C(LJ_nP_n).
\label{eq:smooth-36}
\end{equation} The fixed right composition has operator norm at most one, so, by
\eqref{eq:smooth-3}, it does not increase any right-factor derivative norm. Moreover
\begin{equation}
\operatorname{Ran}\overline T_n(t)=\operatorname{Ran}T_n(t),
\label{eq:smooth-37}
\end{equation} because \(J_n^*\) maps onto \(H_n^{\mathrm{eff}}\).
Thus any image-respecting factorization of \(\overline T_n\)
gives one of \(T_n\) with the same bounds.

\subsubsection{Interpolating a sequence of counterexamples}\label{sec:smooth-3-3}

For fixed \(M,D,c\), failure of \(\mathrm{FT}(d,r,N)\) means
\[\forall s\geq\max(M,D)\ \forall\delta\in(0,1)\
\forall B<\infty\ \exists(H,T)\] of rank at most \(r\) satisfying
\eqref{eq:smooth-7} but admitting no image-respecting smooth factors
of width \(N\) on \((-\delta,\delta)\) with \(C^M\) norm sum at most
\(B\). We may restrict to \(s\geq\max(M,D)\) because increasing \(s\)
strengthens the hypothesis.

For \(n\geq2\), choose a counterexample with
\begin{equation}
s_n\geq\max(n,M,D),\qquad \delta_n=1/n,\qquad B_n=n.
\label{eq:smooth-38}
\end{equation} Pass to a subsequence as above. The derivative lower bound
passes to the limit,
\begin{equation}
\max_{a\leq D}\|T_\infty^{(a)}(0)\|_{\mathrm{HS}}\geq c.
\label{eq:smooth-39}
\end{equation} Let \(k\leq D\) be the first order of a nonzero derivative at zero.

On one fixed compact \(t\)-interval containing zero in its interior, choose a further
subsequence, retaining its original indices \(n_\ell\), such that
\begin{equation}
\|\overline T_{n_\ell}-T_\infty\|_{C^\ell}\leq2^{-\ell^2}.
\label{eq:smooth-40}
\end{equation} Put \(u_\ell=2^{-\ell}\), and take smooth bumps \(\psi_\ell(u)\) equal to
one at \(u_\ell\), supported in \((u_\ell-u_\ell/8,u_\ell+u_\ell/8)\), with
\(|\psi_\ell^{(a)}|\leq C_a2^{(\ell+3)a}\). These supports are disjoint. Define
\begin{equation}
\mathcal T(u,t)=T_\infty(t)+
\sum_\ell\psi_\ell(u)(\overline T_{n_\ell}(t)-T_\infty(t)).
\label{eq:smooth-41}
\end{equation} For fixed mixed orders \(a,b\) and \(\ell\geq b\), the
corresponding derivatives of the summands have Hilbert--Schmidt norm
at most \(C_a2^{(\ell+3)a-\ell^2}\). All mixed derivative series
therefore converge uniformly on the fixed box, and the sum is norm-smooth, including at
\(u=0\). It equals the selected inputs at \(u=u_\ell\), and equals \(T_\infty\) at
\(u=0\).

Only the selected slices need the rank bound. Preparation and division
apply to the whole interpolating family. It now suffices to factor the
selected slices for all large \(\ell\) on a fixed interval \((-b,b)\)
with a uniform \(C^M\) bound. Restriction to
\((-1/n_\ell,1/n_\ell)\) and \eqref{eq:smooth-36} would then
contradict \eqref{eq:smooth-38}.

\subsection{The finite-type step in the rank induction}\label{sec:smooth-4}

Assume \(r\geq1\) and \(P(d-1,r-1)\); let \(n=W_{r-1}\). We prove
\(\mathrm{FT}(d,r,n+1)\) by factoring the selected slices. The order
\(k\) of the first nonzero derivative of \(T_\infty\) at zero
determines the choice of pivot.

\subsubsection{A nonzero limiting value}\label{sec:smooth-4-1}

If \(k=0\), choose unit input and output vectors for which the
corresponding entry of \(T_\infty(0)\) is nonzero. On one smaller
interval, all sufficiently late slices then have the splitting
\begin{equation}
T=\begin{pmatrix}x&y\\z&W\end{pmatrix}:
\mathbb R\oplus H'\to\mathbb R\oplus\mathbb R^{d-1},
\qquad |x|\geq c_0>0.
\label{eq:smooth-42}
\end{equation} The Schur complement \begin{equation}
S=W-zx^{-1}y
\label{eq:smooth-43}
\end{equation} has rank at most \(r-1\). On a smaller compact interval, its derivatives
of each fixed order are uniformly bounded by smooth convergence and
the lower bound on \(|x|\).

Apply \(P(d-1,r-1)\), after a fixed affine rescaling, with selected factor order \(M\).
It gives \(S=D_SL_S\) with width \(n\), a common \(C^M\) bound on one fixed inner
interval, and \(\operatorname{Ran}D_S(t)\subseteq\operatorname{Ran}S(t)\). Then
\begin{equation}
C=\begin{pmatrix}x&0\\z&D_S\end{pmatrix},
\qquad
L=\begin{pmatrix}1&x^{-1}y\\0&L_S\end{pmatrix}
\label{eq:smooth-44}
\end{equation} have product \(T\), width \(n+1\), and a common \(C^M\) bound. The first
left column is \(T(1,0)\). Also \begin{equation}
\binom0{S\xi}
=T\binom0\xi-T\binom10\,x^{-1}y\xi
\label{eq:smooth-45}
\end{equation} for every \(\xi\in H'\); hence all remaining left columns are in
\(\operatorname{Ran}T\). These factors contradict \eqref{eq:smooth-38}. For \(r=1\),
\(n=0\) and \(S=0\), so the same computation produces a single dyad.

\subsubsection{\texorpdfstring{Preparation and shears for
\(k\geq1\)}{Preparation and shears for positive k}}\label{sec:smooth-4-2}

Choose unit input and output vectors for which the corresponding
entry of \(T_\infty^{(k)}(0)\) is nonzero. All lower derivatives
vanish at zero, so the corresponding entry \(f(u,t)\) of
\eqref{eq:smooth-41} has exact \(t\)-order \(k\) at the origin.

By \eqref{eq:smooth-22}, on a box about the origin,
\begin{equation}
f=\chi h,\quad \chi\ne0,\quad
h=t^k+\sum_{\nu<k}h_\nu(u)t^\nu,\quad h_\nu(0)=0.
\label{eq:smooth-46}
\end{equation} Divide the first output row by \(\chi\), obtaining
\[T_1=\begin{pmatrix}h&Y\\Z&W_1\end{pmatrix}.\] Apply \eqref{eq:smooth-20} to the single
Banach dividend \((Y,Z)\in\operatorname{HS}(H',\mathbb R)\oplus\mathbb R^{d-1}\). On one
smaller box,
\begin{equation}
Y=ha+y,\qquad Z=hb+z,
\label{eq:smooth-47}
\end{equation} where \(a:H'\to\mathbb R\), \(b:\mathbb R\to\mathbb R^{d-1}\) are smooth,
and \(y,z\) are polynomials in \(t\) of degree less than \(k\), with smooth
Banach-valued coefficients in \(u\).

Define invertible shears
\begin{equation}
P_s=\begin{pmatrix}1&0\\-b&I_{d-1}\end{pmatrix},\qquad
Q_s=\begin{pmatrix}1&-a\\0&I_{H'}\end{pmatrix}.
\label{eq:smooth-48}
\end{equation} Their inverses are obtained by changing the minus signs to plus signs.
Direct multiplication gives \begin{equation}
T_2=P_sT_1Q_s=\begin{pmatrix}h&y\\z&W\end{pmatrix},
\qquad W=W_1-hba-by-za.
\label{eq:smooth-49}
\end{equation} Here \(ba,by,za\) map \(H'\) into \(\mathbb R^{d-1}\).

On a smaller compact box the smoothness of the family bounds each
fixed \(t\)-derivative of these fields and of the inverse transformations.

On each selected slice, the transformations preserve rank. Set \begin{equation}
R_\ell=h_\ell W_\ell-z_\ell y_\ell.
\label{eq:smooth-50}
\end{equation} Away from the finitely many real zeros of the monic \(h_\ell\), the Schur
rank identity gives \(\operatorname{rank}R_\ell\leq r-1\). Closedness of that rank
condition extends it to every point, including all zeros of \(h_\ell\).

\subsubsection{Derivative orders and rescaling}\label{sec:smooth-4-3}

Choose \(b_0>0\) with \([-4b_0,4b_0]\) inside the common \(t\)-box, and keep the late
\(u_\ell\) in a compact inner parameter interval. The coefficients \(h_\nu(u_\ell)\)
tend to zero. For any fixed \(\varepsilon>0\), if
\[\sum_{\nu<k}|h_\nu(u_\ell)|\varepsilon^{\nu-k}<1,\] a root with modulus at least
\(\varepsilon\) would contradict its defining equation after division by its \(k\)-th
power. Thus all roots eventually have modulus less than \(b_0/2\).

Choose \(s_*\geq M\) from the rational theorem with the sizes, degrees
and rank fixed above for \([-b_0,b_0]\). Apply \(P(d-1,r-1)\) to
\(t\mapsto R_\ell(2b_0t)\) at factor order \(s_*+k\). In the original
variable the curve is defined on \((-4b_0,4b_0)\), and the input norm
is taken on \([-7b_0/2,7b_0/2]\). Smoothness on the common box bounds
this norm uniformly in \(\ell\), since the required order is finite
and the rescaling fixed. On \((-9b_0/4,9b_0/4)\) we obtain
\begin{equation}
R_\ell=D_\ell L_\ell,\qquad
\operatorname{Ran}D_\ell(t)\subseteq\operatorname{Ran}R_\ell(t),
\label{eq:smooth-51}
\end{equation} with \(n\) columns and a uniform \(C^{s_*+k}\) bound on \([-2b_0,2b_0]\).
For \(r=1\), \(R_\ell=0,n=0\), and these are empty zero maps.

\subsubsection{Monic division of the lower-rank factors}\label{sec:smooth-4-4}

Apply \eqref{eq:smooth-23} on \([-2b_0,2b_0]\) at output order \(s_*\).
\begin{equation}
D_\ell=h_\ell U_\ell+\alpha_\ell,\qquad
L_\ell=h_\ell V_\ell+\beta_\ell.
\label{eq:smooth-52}
\end{equation} The quotient and remainder maps act between the same
spaces as the factors,
\begin{equation}
U_\ell,\alpha_\ell:\mathbb R^n\to\mathbb R^{d-1},\qquad
V_\ell,\beta_\ell:H'\to\mathbb R^n.
\label{eq:smooth-53}
\end{equation} The remainders have degree less than \(k\).
By \eqref{eq:smooth-51} the quotients and remainders are uniformly
bounded through order \(s_*\). The integral and quadratic formulas
give smooth quotients on the surrounding factor domain.

Put \begin{equation}
W_{0,\ell}=W_\ell-h_\ell U_\ell V_\ell
                 -U_\ell\beta_\ell-\alpha_\ell V_\ell.
\label{eq:smooth-54}
\end{equation} Expanding \eqref{eq:smooth-50}--\eqref{eq:smooth-52} yields
\begin{equation}
h_\ell W_{0,\ell}=z_\ell y_\ell+\alpha_\ell\beta_\ell.
\label{eq:smooth-55}
\end{equation} The right side is a polynomial in \(t\) with operator
coefficients. By \eqref{eq:smooth-3} and \eqref{eq:smooth-54},
\(W_{0,\ell}\) is smooth with a uniform \(C^{s_*}\) bound.

At a real root \(a\) of \(h_\ell\) of multiplicity \(q\), the derivatives through order
\(q-1\) of the right side in \eqref{eq:smooth-55} vanish. Polynomial division by
\((t-a)^q\) therefore cancels that factor, even for Banach-valued coefficients. The
rational quotient of the right side by \(h_\ell\) is therefore regular
on the real interval and equals \(W_{0,\ell}\). Nonreal roots may remain.

\subsubsection{A rational matrix with finite-dimensional input}\label{sec:smooth-4-5}

Let \(w\) denote the unit vector on the first input axis. Introduce
the auxiliary input and output spaces
\[\mathcal H_{\mathrm{aux}}=\mathbb Rw\oplus H'\oplus\mathbb R^n,
\qquad
\mathbb R\oplus\mathbb R^{d-1}\oplus\mathbb R^n.\] Define
\begin{equation}
\mathcal M_\ell=
\begin{pmatrix}
h_\ell&y_\ell&0\\
z_\ell&W_{0,\ell}&\alpha_\ell\\
0&\beta_\ell&h_\ell I_n
\end{pmatrix}.
\label{eq:smooth-56}
\end{equation} Over rational functions it has the factorization \begin{equation}
\mathcal M_\ell=
\begin{pmatrix}
h_\ell&0\\
z_\ell&\alpha_\ell\\
0&h_\ell I_n
\end{pmatrix}
\begin{pmatrix}
1&y_\ell/h_\ell&0\\
0&\beta_\ell/h_\ell&I_n
\end{pmatrix}.
\label{eq:smooth-57}
\end{equation} Equation \eqref{eq:smooth-55} gives precisely the middle product block.
The minor formed by the first row and the last \(n\) rows, and by the column
corresponding to \(w\) and the last \(n\) columns, is \(h_\ell^{n+1}\).
Thus its generic rank is exactly \(n+1\), including when \(n=0\).

Let \(E_\ell\subset\mathcal H_{\mathrm{aux}}\) be spanned by \(w\),
the \(n\) added coordinate directions, the coefficient vectors of
\(y_\ell^*\) and the ranges of the coefficient operators of
\(\beta_\ell^*:\mathbb R^n\to H'\). Each polynomial has at most
\(k\) coefficients, so
\begin{equation}
\dim E_\ell\leq1+k+nk+n=(n+1)(k+1).
\label{eq:smooth-58}
\end{equation} For a vector orthogonal to \(E_\ell\), the first and last input
coordinates are zero, and both \(y_\ell,\beta_\ell\) annihilate its \(H'\) component.
Equation \eqref{eq:smooth-55} makes \(W_{0,\ell}\) annihilate that component when
\(h_\ell\ne0\), and continuity gives the same conclusion at the real roots.
Thus \(\mathcal M_\ell\) annihilates \(E_\ell^\perp\). Since \(E_\ell\)
is independent of \(t\), so does every derivative.

Choose orthonormal coordinates on \(E_\ell\), and pad by zero input columns to size
\((n+1)(k+1)\). Restriction preserves the Hilbert--Schmidt norm and the pointwise output
image. With common denominator \(h_\ell\), the numerator degrees are at most \(2k\), and
the denominator degree is \(k\). Cancelling real removable factors
only lowers these degrees. This verifies the sizes, degree bound and
generic rank used to choose \(s_*\).

The bounds on \(W_{0,\ell}\) and the polynomial blocks give a uniform
\(C^{s_*}\) bound on these matrices by the direct-sum norm identities.
In particular, \eqref{eq:smooth-58} is independent of the derivative
order chosen for the factors.

\subsubsection{Rational factorization and image-preserving
reconstruction}\label{sec:smooth-4-6}

The rational interval input now supplies width-\((n+1)\) factors \begin{equation}
\mathcal M_\ell=C_{0,\ell}L_{0,\ell},\qquad
\operatorname{Ran}C_{0,\ell}(t)=\operatorname{Ran}\mathcal M_\ell(t),
\label{eq:smooth-59}
\end{equation} regular on \([-b_0,b_0]\), with a common \(C^M\) bound.
Here we precompose the finite right factor with orthogonal projection
onto \(E_\ell\), followed by the coordinate map and zero padding.
This contraction preserves the product because \(\mathcal M_\ell\)
annihilates \(E_\ell^\perp\). It also preserves the upper bounds on
all Hilbert--Schmidt norms, even if the padded dimension exceeds that
of the auxiliary space.

Define \[\mathsf A_\ell=
\begin{pmatrix}1&0&0\\0&I_{d-1}&U_\ell\end{pmatrix}
:\mathbb R^{d+n}\to\mathbb R^d,\] \begin{equation}
\mathsf B_\ell=
\begin{pmatrix}1&0\\0&I_{H'}\\0&V_\ell\end{pmatrix}
:\mathbb R\oplus H'\to\mathcal H_{\mathrm{aux}}.
\label{eq:smooth-60}
\end{equation} Direct multiplication gives \begin{equation}
T_{2,\ell}=\mathsf A_\ell\mathcal M_\ell\mathsf B_\ell.
\label{eq:smooth-61}
\end{equation} In particular its lower-right block is
\[W_{0,\ell}+\alpha_\ell V_\ell+U_\ell\beta_\ell
       +h_\ell U_\ell V_\ell=W_\ell.\]

To check image containment even at roots of \(h_\ell\), use the
following identity at every point, for all \(\xi\in H'\).
\begin{equation}
\binom0{R_\ell\xi}
=h_\ell T_{2,\ell}\binom0\xi
       -T_{2,\ell}\binom10\,y_\ell\xi.
\label{eq:smooth-62}
\end{equation} Consequently, by \eqref{eq:smooth-51}, the embedded columns of
\(D_\ell\) lie in \(\operatorname{Ran}T_{2,\ell}\). The three input blocks of
\(\mathsf A_\ell\mathcal M_\ell\) are exactly \begin{equation}
T_{2,\ell}\binom10,\qquad
T_{2,\ell}|_{H'}-\binom0{D_\ell}V_\ell,\qquad
\binom0{D_\ell}.
\label{eq:smooth-63}
\end{equation} They all have image in \(\operatorname{Ran}T_{2,\ell}\). Equations
\eqref{eq:smooth-59} and \eqref{eq:smooth-63} imply \begin{equation}
\operatorname{Ran}(\mathsf A_\ell C_{0,\ell})(t)
\subseteq\operatorname{Ran}T_{2,\ell}(t).
\label{eq:smooth-64}
\end{equation} If \(R_\ell(t)=0\),
\eqref{eq:smooth-51} gives \(D_\ell(t)=0\). If \(T_{2,\ell}(t)=0\), all blocks in
\eqref{eq:smooth-63} vanish, so the reconstructed left factor vanishes.
Both steps use pointwise image containment in
\eqref{eq:smooth-51} and \eqref{eq:smooth-59}.

Finally let \(O\) be the original fixed output orthogonal change and
\(J_0:\mathbb R\oplus H'\to\mathscr H\) the fixed input identification.
Undo the transformations by setting \[C_\ell=
O^{\mathsf T}\operatorname{diag}(\chi_\ell,I_{d-1})
P_{s,\ell}^{-1}\mathsf A_\ell C_{0,\ell},\] \begin{equation}
L_\ell^{\mathrm{final}}=
L_{0,\ell}\mathsf B_\ell Q_{s,\ell}^{-1}J_0^*.
\label{eq:smooth-65}
\end{equation} Their product is the embedded original slice. The invertible output
maps transport \eqref{eq:smooth-64} to its original image, while the invertible input
maps do not change that image. All finite products have a common \(C^M\) bound, by
\eqref{eq:smooth-3}, the common-box bounds, and \(s_*\geq M\). The identity in the
\(H'\) block of \(\mathsf B_\ell,Q_{s,\ell}\) is estimated only in operator norm. Return
to the original \(H_{n_\ell}\) using \eqref{eq:smooth-36}.

The resulting factors are smooth on the fixed interval \((-b_0,b_0)\) and uniformly
bounded through order \(M\). This contradicts \eqref{eq:smooth-38}. We have proved
\begin{equation}
P(d-1,r-1)\ \Longrightarrow\
\mathrm{FT}(d,r,1+W_{r-1}).
\label{eq:smooth-66}
\end{equation}

\subsection{Factors with finite-order control}\label{sec:smooth-5}

Fix \(1\leq r\leq d\) and let \(N=N_r\). For each integer \(j\geq0\)
we use \(\mathrm{FT}(d,r,N)\) to construct image-respecting factors of
width \(3N\) on \(J\). The pair will be \(C^j\), smooth off \(E_X\)
and have zero \(j\)-jets on \(E_X\). Under the normalization
\(\|X\|_{s_j,Q}\leq1\) we obtain a uniform \(C^j(K_2)\) bound.
The neighborhoods used near high-order zeros may depend on higher
derivatives, but the bound is uniform in them.

If \(\|X\|_{s_j,Q}=0\), then \(X\) vanishes on \(J\), and we use zero factors.
Otherwise, normalizing and restoring the square-root factor at the end reduces the
construction to the indicated unit bound.

\subsubsection{The Lipschitz finite-jet scale}\label{sec:smooth-5-1}

Put \(M=j+1\), and use \(s_j\) from \eqref{eq:smooth-9}. Define on \(J\)
\begin{equation}
r_0(x)=\max_{0\leq a<2M}
\|X^{(a)}(x)\|_{\mathrm{HS}}^{1/(2M-a)},
\qquad r(x)=\min(1/8,r_0(x)).
\label{eq:smooth-67}
\end{equation} Taylor's formula, using \(\|X^{(2M)}\|_{0,Q}\leq1\),
gives, for \(p=2M-a\) and a segment inside \(Q\), \begin{equation}
\|X^{(a)}(y)\|
\leq\sum_{b=0}^{p-1}
 r_0(x)^{p-b}\frac{|y-x|^b}{b!}
 +\frac{|y-x|^p}{p!}
\leq(r_0(x)+|y-x|)^p.
\label{eq:smooth-68}
\end{equation} The last inequality follows by comparing coefficients with the binomial
expansion. Taking roots and maxima, and then interchanging \(x,y\), proves
\(|r_0(x)-r_0(y)|\leq|x-y|\). Taking a minimum with a constant preserves this Lipschitz
bound.

The corresponding zero set is \begin{equation}
Z_M=\{x\in J:X^{(a)}(x)=0\ (0\leq a<2M)\}.
\label{eq:smooth-69}
\end{equation} For \(r(x)>0\), use the fixed-center normalization \begin{equation}
X_x(t)=r(x)^{-2M}X(x+r(x)t),\qquad -1<t<1.
\label{eq:smooth-70}
\end{equation} Every such source interval lies inside \(Q\).
Normalization gives \(r_0\leq1\), hence \(r_0(x)\leq8r(x)\).
For \(a<2M\), divide the Taylor sum in \eqref{eq:smooth-68} by
\(r(x)^{2M-a}\) and use \(|y-x|\leq r(x)\). This bounds the
\(a\)-th derivative of \(X_x\) by
\(8^{2M-a}e^{1/8}<B_M=3\cdot8^{2M}\). For \(2M\leq a\leq s_j\),
the scaling factor is \(r(x)^{a-2M}\leq1\).

Choose an index attaining \(r_0(x)\). Since \(r(x)\leq r_0(x)\),
the corresponding derivative of \(X_x\) has norm at least one at zero.
Thus \(X_x/B_M\) satisfies \eqref{eq:smooth-7} with
\[D=2M-1,\qquad c=B_M^{-1},\qquad
s=s_{\mathrm{FT}}(d,r;M,D,c).\] Let \(\delta_M\) denote the resulting radius.
Returning to the original variable and multiplying both factors by
\(\sqrt{B_M}\,r(x)^M\) gives a smooth pair \(C_x,L_x\) on
\((x-\delta_Mr(x),x+\delta_Mr(x))\), of width \(N\), with exact product \(X\), image
containment, and \begin{equation}
\|C_x^{(a)}(t)\|_{\mathrm F}
+\|L_x^{(a)}(t)\|_{\mathrm{HS}}
\leq A_M r(x)^{M-a}\quad(0\leq a\leq M).
\label{eq:smooth-71}
\end{equation} Here the radius \(r(x)\) is fixed at the chart center
throughout differentiation.

\subsubsection{Two-color gluing and derivative estimates}\label{sec:smooth-5-2}

On \(O=J\setminus Z_M\), put \begin{equation}
\lambda(x)=\min(r(x),\operatorname{dist}(x,\mathbb R\setminus J)).
\label{eq:smooth-72}
\end{equation} It is positive and 1-Lipschitz. Since \(r\) is zero on \(Z_M\),
\(\lambda(x)\leq\operatorname{dist}(x,\mathbb R\setminus O)\).

In each component of \(O\), choose a node \(x_0\). For
\(0<h\leq\min(1/32,\delta_M/8)\), generate nodes by
\(x_{i+1}=x_i+h\lambda(x_i)\) for \(i\geq0\) and
\(x_{i-1}=x_i-h\lambda(x_i)\) for \(i\leq0\).
They stay in their component and cannot accumulate at an
interior point, because \(\lambda\) has a positive local lower bound. Hence the forward
and backward nodes converge to the two ends of the component. Writing
\(g_i=x_{i+1}-x_i\), the Lipschitz inequality gives the two-sided comparisons
\begin{equation}
\frac{h}{1+h}\lambda(x_i)
\leq g_{i-1},g_i
\leq\frac{h}{1-h}\lambda(x_i).
\label{eq:smooth-73}
\end{equation}

Choose a smooth nondecreasing \(\theta\), equal to zero for \(t\leq3/8\) and to
\(\pi/2\) for \(t\geq5/8\). On each node gap, set \begin{equation}
\rho_i(x)=\cos\theta((x-x_i)/g_i),\qquad
\rho_{i+1}(x)=\sin\theta((x-x_i)/g_i),
\label{eq:smooth-74}
\end{equation} with all other functions zero there. These definitions are constant near
the nodes, so they define smooth functions on the component. They satisfy
\begin{equation}
\sum_i\rho_i^2=1,\qquad
\operatorname{supp}\rho_i\subset
[x_i-5g_{i-1}/8,\ x_i+5g_i/8].
\label{eq:smooth-75}
\end{equation} The supporting interval lies strictly inside the factor chart centered at
\(x_i\), by \eqref{eq:smooth-73} and the choice of \(h\). Non-neighboring support
closures are disjoint: between the supports for \(i\) and \(i+2\) there is a gap of at
least \(3(g_i+g_{i+1})/8\). Assign parity colors independently in each component. Across
distinct components the individual support closures are also disjoint.

The cover is locally finite on \(O\). For each \(a\), \begin{equation}
|\rho_i^{(a)}|\leq C_{M,a}\lambda(x_i)^{-a}.
\label{eq:smooth-76}
\end{equation} On any fixed compact inner interval, active centers have
\(\lambda(x_i)\geq c\,r(x_i)\), with \(c>0\) depending only on that compact and the
fixed geometry. For \(K_2\), one may use a fixed \(c\), for example \(1/2\), since
\(r\leq1/8\) and supports move the center by less than \(r(x_i)/2\). Also, the Lipschitz
property and the much smaller support radii give \begin{equation}
r(x)\asymp r(x_i)
\label{eq:smooth-77}
\end{equation} on active supports, with uniform constants.

The product rule, \eqref{eq:smooth-71}, and \eqref{eq:smooth-76} show that
a term with \(a\) derivatives on the cutoff and \(\ell-a\) on a factor is bounded by
\begin{equation}
C r(x_i)^{-a}r(x_i)^{M-\ell+a}
=C r(x_i)^{M-\ell}.
\label{eq:smooth-78}
\end{equation} Sum the localized factors within each color. Concatenate
the two left sums and stack the right sums. At most one summand per
color is active at each point, so all cross terms vanish. This gives factors
\(C^{\mathrm{old}},L^{\mathrm{old}}\) of width \(2N\) on \(O\), with \begin{equation}
C^{\mathrm{old}}L^{\mathrm{old}}
=\sum_i\rho_i^2X=X
\label{eq:smooth-79}
\end{equation} and pointwise image containment. On each fixed compact inner interval,
\begin{equation}
\|(C^{\mathrm{old}},L^{\mathrm{old}})^{(\ell)}(x)\|
\leq C r(x)^{M-\ell}\quad(\ell\leq M,\ x\in O).
\label{eq:smooth-80}
\end{equation}

Extend both fields by zero at \(Z_M\). Since \(r(x)\leq\operatorname{dist}(x,Z_M)\),
estimates \eqref{eq:smooth-80} give continuous zero extensions of derivatives through
\(j=M-1\). To identify the derivative of the order-\((\ell-1)\) field at \(z\in Z_M\),
note that its norm difference quotient is bounded by \begin{equation}
C|x-z|^{M-\ell}\longrightarrow0\quad(1\leq\ell\leq j).
\label{eq:smooth-81}
\end{equation} Thus the extension is \(C^j\) in norm and has zero
\(j\)-jets on \(Z_M\).

Near \(E_X\) the decay is faster than every power of the distance.
Indeed, on compact subintervals Taylor's formula at a nearest flat
point gives this decay for every derivative in \eqref{eq:smooth-67}.
Increasing the Taylor order compensates for taking the finitely many
roots in that formula. Thus \(r_0\), and by \eqref{eq:smooth-80} both
factors through order \(j=M-1\), have the same decay. Its constants may
depend on higher derivatives of \(X\), whereas the uniform \(C^j\)
bound uses only \(s_j\).

\subsubsection{Zeros of high finite order}\label{sec:smooth-5-3}

Outside \(E_X\), this pair can fail to be smooth only at points
\(z\in Z_M\setminus E_X\). At each such point there is a first nonzero derivative order
\(k_z\geq2M\), and Banach Taylor division gives \begin{equation}
X(z+t)=t^{k_z}Y_z(t),\qquad
Y_z(0)=X^{(k_z)}(z)/k_z!\ne0.
\label{eq:smooth-82}
\end{equation} The field \(Y_z\) is norm-smooth. It has rank at most \(r\) away from
zero, and hence also at zero, by closedness of the rank condition. Its value stays
nonzero on a small interval, so \(z\) is isolated among the zeros of \(X\). These points
are locally finite in \(J\setminus E_X\); an interior accumulation of distinct zeros
cannot occur at a nonflat zero.

Apply \(\mathrm{FT}(d,r,N)\) with \(M=j+1\), \(D=0\) and \(c=1/2\),
obtaining \(s_0,\delta_0,B_0\). For
\(a_z=2\|Y_z(0)\|>0\), choose a source scale \(\varepsilon_z>0\) so small that
\[\tau\longmapsto a_z^{-1}Y_z(\varepsilon_z\tau)\] has \(C^{s_0}((-1,1))\) norm at most
one. Continuity gives this for order zero, and the factor
\(\varepsilon_z^a\) gives it for each positive order \(a\leq s_0\).
The value at zero has norm \(1/2\). The finite-type assertion,
followed by rescaling, gives smooth image-respecting factors
\begin{equation}
Y_z=A_zB_z
\label{eq:smooth-83}
\end{equation} of width \(N\) on a neighborhood of zero.

An exact local pair for \(X\) is \begin{equation}
\widetilde C_z(t)=t^M A_z(t),\qquad
\widetilde L_z(t)=t^{k_z-M}B_z(t).
\label{eq:smooth-84}
\end{equation} Both powers are at least \(M\). On a fixed preliminary collar of radius
less than one, \begin{equation}
\|\widetilde C_z^{(\ell)}(t)\|
+\|\widetilde L_z^{(\ell)}(t)\|
\leq K_z|t|^{M-\ell}\quad(0\leq\ell\leq j).
\label{eq:smooth-85}
\end{equation} The finite constant \(K_z\) is fixed before the final collar is
shortened.
The left factor has image in \(\operatorname{Ran}X(z+t)\) for \(t\ne0\), because this
equals \(\operatorname{Ran}Y_z(t)\); it is zero at \(t=0\). Both factors have zero
derivatives through order \(j\) at the center.

Choose pairwise disjoint collars \(|x-z|<\delta_z\), inside the preliminary domains and
containing no other zero. Also require
\(\delta_z<\operatorname{dist}(z,\mathbb R\setminus J)/16\). Near such a collar,
\(r(x)\leq|x-z|\). Active chart centers in its vicinity then have \(r(x_i)\) much
smaller than their distance to the artificial ends; thus \(\lambda(x_i)=r(x_i)\) there.
Consequently, the old-factor estimates needed for the replacement have constants
uniform in \(z\), even for zeros near the ends of \(J\).

Choose smooth \(\varphi_z,\eta_z\) with \(\varphi_z^2+\eta_z^2=1\).
Take \((\varphi_z,\eta_z)=(0,1)\) near \(z\) and \((1,0)\) near
the collar boundary. Rescaling a fixed pair bounds the \(a\)-th
derivatives by \(C_a\delta_z^{-a}\).
Multiply both old factors by \(\varphi_z\) on the collar and both new factors by
\(\eta_z\). Use the same \(N\) extra columns on every disjoint collar.
The product there is
\begin{equation}
\varphi_z^2X+\eta_z^2X=X.
\label{eq:smooth-86}
\end{equation} The possibly nonsmooth old fields are multiplied by zero near \(z\), so
the new pair is smooth there.

Every derivative of order \(\ell\leq j\) of a new localized factor, and every
old-factor cutoff correction of such an order, is bounded by \begin{equation}
C_j(C_M+K_z)\delta_z^{M-\ell}.
\label{eq:smooth-87}
\end{equation} For the old term use \eqref{eq:smooth-78} with
\(r(x)\leq|x-z|\), and for the new term use \eqref{eq:smooth-85}. Since
\(M-j=1\), the radii can be chosen after \(K_z\) to make all these bounds at most one.

If \(E_X\ne\varnothing\), also impose \begin{equation}
\delta_z<\tfrac14 d(z,E_X),\qquad
C_j(C_M+K_z)\delta_z
\leq\min\{1,d(z,E_X)/2\}^{q_z},
\label{eq:smooth-88}
\end{equation} where the positive integers \(q_z\) tend to infinity whenever
\(d(z,E_X)\to0\). For example, choose \(q_z\geq1/d(z,E_X)\) when that distance is small.
This is possible because each \(z\notin E_X\) has positive distance locally, and the
collar may be arbitrarily shortened. At a point of the collar, \begin{equation}
d(x,E_X)\geq d(z,E_X)-\delta_z\geq d(z,E_X)/2.
\label{eq:smooth-89}
\end{equation} Equations \eqref{eq:smooth-87}--\eqref{eq:smooth-89}, with
\(\delta_z\leq1\), give every eventual distance-power bound for each available
derivative as collars approach \(E_X\). If \(E_X=\varnothing\), only the uniform bound
is imposed.

Off \(E_X\), the modifications are locally finite and smooth. Near \(E_X\), the old
fields and their corrections satisfy the distance-power estimates just proved; extension
by zero and the same norm difference-quotient argument as in \eqref{eq:smooth-81} give a
\(C^j\) pair with zero \(j\)-jets. Disjointness of the collars eliminates
cross terms between different centers. Thus \(3N\) columns suffice and
the uniform \(C^j(K_2)\) bound uses only the normalized input order
\(s_j\), even when \(k_z\) and \(K_z\) are unbounded.

\subsection{Smooth gluing across the set of flat zeros}\label{sec:smooth-6}

Fix the final output order \(m\). Normalize by \begin{equation}
B=\|X\|_{s_{m+1},Q}.
\label{eq:smooth-90}
\end{equation} If \(B=0\), then \(X=0\) on a neighborhood of \(U_*\), and zero factors
suffice. Assume \(B>0\) and replace \(X\) by \(X/B\) until the last step.

Let \(F_0=(C_0,L_0)\) be the pair constructed at order \(m+1\). It has width
\(3N\), is smooth off \(E_X\), has zero jets through order \(m+1\) on that set, and
\begin{equation}
\|F_0\|_{m+1,K_2}\leq K_{m+1}
\label{eq:smooth-91}
\end{equation} with a constant depending only on \(d,r,m\) and the fixed geometry. For
each \(\ell\geq1\), choose a pair \(F_\ell=(C_\ell,L_\ell)\) of order
\begin{equation}
p_\ell=m+1+\ell.
\label{eq:smooth-92}
\end{equation} All pairs factor the same normalized input on the
same Hilbert space. Their higher norms may be arbitrarily large.

\subsubsection{An explicit regularized distance}\label{sec:smooth-6-1}

Set \[Z=(E_X\cap[-3/2,3/2])\cup(\mathbb R\setminus J).\] This is a closed subset of
\(\mathbb R\). For each component \((a,b)\) of \(J\setminus E_X\), define
\begin{equation}
\Delta(x)=\frac{(x-a)(b-x)}{b-a},
\label{eq:smooth-93}
\end{equation} and set \(\Delta=0\) on \(Z\). Off \(Z\), it is smooth and satisfies
\begin{equation}
\tfrac12 d(x,Z)\leq\Delta(x)\leq d(x,Z),\quad
|\Delta'|\leq1,\quad
|\Delta''|\leq(2\Delta)^{-1},\quad
\Delta^{(a)}=0\ (a\geq3).
\label{eq:smooth-94}
\end{equation} The derivative statements hold on each individual complementary interval.
For the second derivative, \(|\Delta''|=2/(b-a)\) and \(\Delta\leq(b-a)/4\).

For some \(\varepsilon_{\mathrm{geom}}>0\) depending only on the domains,
if \(x\in K_1\) and \(0<\Delta(x)<\varepsilon_{\mathrm{geom}}\), then a
nearest point of \(Z\) belongs to \(E_X\cap K_2\). Indeed,
\(d(x,Z)\leq2\Delta(x)\), whereas \(K_1\) lies at a fixed positive distance from the
artificial endpoints and from the complement of \(K_2\). In that situation
\begin{equation}
d(x,E_X)=d(x,Z)\leq2\Delta(x).
\label{eq:smooth-95}
\end{equation} We therefore need vanishing jets only on \(E_X\).
If \(E_X\cap K_2\) is empty, the small-distance region in \(K_1\) is empty.

\subsubsection{Peano estimates and a partition on shells}\label{sec:smooth-6-2}

For the \(C^{p_\ell}\) field \(F_\ell\), the derivative of highest available order has
a modulus of continuity \(\omega_\ell\) on \(K_2\). Integrating from a nearest flat
point and using the vanishing jets through that order gives, for \(0\leq b\leq p_\ell\),
\begin{equation}
\|F_\ell^{(b)}(x)\|
\leq\frac{\omega_\ell(d(x,E_X))}{(p_\ell-b)!}
              d(x,E_X)^{p_\ell-b}
\label{eq:smooth-96}
\end{equation} in the region of \eqref{eq:smooth-95}. For \(b=p_\ell\)
this follows directly from continuity and vanishing at the nearest flat point.

Choose positive radii \(\rho_\ell\), \(\ell\geq1\), recursively, with \begin{equation}
\rho_1<\min(1/4,\varepsilon_{\mathrm{geom}}),\qquad
\rho_{\ell+1}\leq\rho_\ell/8,
\label{eq:smooth-97}
\end{equation} small enough that \begin{equation}
\|F_\ell^{(b)}(x)\|\leq\Delta(x)^{p_\ell-b}
\quad
(x\in K_1,\ 0<\Delta(x)\leq\rho_\ell,\ 0\leq b\leq p_\ell).
\label{eq:smooth-98}
\end{equation} Such radii exist by \eqref{eq:smooth-95}--\eqref{eq:smooth-96}, since
for each fixed \(\ell\) there are only finitely many derivative orders and
\(\omega_\ell(h)\to0\). The radii may depend on the uncontrolled high norms, but the
coefficient one in \eqref{eq:smooth-98} does not.

Take a fixed smooth step \(\eta\), zero on \((-\infty,5/8]\) and one on
\([3/4,\infty)\), and put for \(t>0\)
\[s_\ell(t)=\sin\!\left(\frac\pi2\eta(t/\rho_\ell)\right),
\qquad
c_\ell(t)=\cos\!\left(\frac\pi2\eta(t/\rho_\ell)\right).\] Define \begin{equation}
\chi_0=s_1,\qquad \chi_\ell=c_\ell s_{\ell+1}\quad(\ell\geq1).
\label{eq:smooth-99}
\end{equation} Scale separation implies that \(s_\ell>0\) only where \(s_{\ell+1}=1\),
so \begin{equation}
\chi_\ell^2=s_{\ell+1}^2-s_\ell^2,\qquad
\sum_{\ell\geq0}\chi_\ell(t)^2=1\quad(t>0).
\label{eq:smooth-100}
\end{equation} For \(\ell\geq1\), \begin{equation}
\operatorname{supp}\chi_\ell
\subset[5\rho_{\ell+1}/8,\ 3\rho_\ell/4].
\label{eq:smooth-101}
\end{equation} Distinct same-parity support closures are disjoint, including the outer
support for index zero.

On each transition band the scale of the corresponding step is comparable to \(t\), and
the two transition bands of a given \(\chi_\ell\) are disjoint. Thus \[|\chi_\ell^{(a)}(t)|\leq C_a t^{-a}.\]
Combining this with \eqref{eq:smooth-94} proves \begin{equation}
|D^a(\chi_\ell\circ\Delta)(x)|\leq C'_a\Delta(x)^{-a}.
\label{eq:smooth-102}
\end{equation} For example, a chain-rule term with \(v\) first derivatives and \(w\)
second derivatives of \(\Delta\) has \(v+2w=a\), and its bound is
\(\Delta^{-(v+w)}\Delta^{-w}=\Delta^{-a}\). The constants are independent of all radii
and shell indices.

\subsubsection{Smooth convergence and flatness}\label{sec:smooth-6-3}

On \(U_*\setminus E_X\), form the two parity sums \begin{equation}
C_{\mathrm{ev}}=\sum_{\ell\ \mathrm{even}}\chi_\ell(\Delta)C_\ell,
\qquad
L_{\mathrm{ev}}=\sum_{\ell\ \mathrm{even}}\chi_\ell(\Delta)L_\ell,
\label{eq:smooth-103}
\end{equation} and likewise for odd indices. Every individual term is smooth on a
neighborhood of \(\overline{U_*}\) after zero extension across \(E_X\): on its support
in \(K_1\), \(\Delta\) has a positive lower bound, and the underlying family member is
smooth off \(E_X\).

For \(\ell\geq1\) and \(b\leq p_\ell\), \eqref{eq:smooth-98} and \eqref{eq:smooth-102}
give \begin{equation}
\bigl\|D^b\bigl(\chi_\ell(\Delta)F_\ell\bigr)(x)\bigr\|
\leq C_b\Delta(x)^{p_\ell-b}.
\label{eq:smooth-104}
\end{equation} At each point at most one term of each parity is active.
For fixed \(b\) and large \(L\), the \(b\)-th derivative of either
tail starting at \(L\) is bounded on \(\overline{U_*}\) by
\begin{equation}
C_b\rho_L^{m+1+L-b}\longrightarrow0.
\label{eq:smooth-105}
\end{equation} Since each earlier term is smooth, completeness of
each \(C^b\) space gives norm-smooth sums with termwise derivatives.

For fixed \(b\), the exponents in \eqref{eq:smooth-104} tend to
infinity and every finite initial sum vanishes near \(E_X\).
Since \(\Delta\leq d(x,E_X)\) near \(E_X\), each derivative decays
faster than every power of that distance. Both factors are flat on
\(E_X\cap U_*\), including at accumulation points and boundaries of
open zero regions.

\subsubsection{Uniform bounds independent of the shell radii}\label{sec:smooth-6-4}

For \(b\leq m\), all inner weighted terms in \eqref{eq:smooth-104} are bounded by
\(C_b\), since \(p_\ell-b\geq1\) and \(\Delta\leq\rho_1<1\) on their supports. At each
point, at most two terms are active in total.

For the outer term, where
\(\chi_0(\Delta)\) is constant, \eqref{eq:smooth-91} suffices. On its transition, a
derivative of order \(a\) on the cutoff costs \(C_a\Delta^{-a}\). For \(b\leq m\),
Taylor's formula from the nearest flat point, using only the
controlled \(C^{m+1}\) norm \eqref{eq:smooth-91}, gives \begin{equation}
\|F_0^{(b-a)}(x)\|
\leq C_m K_{m+1}\Delta(x)^{m+1-b+a}.
\label{eq:smooth-106}
\end{equation} The corresponding Leibniz term is therefore bounded by \begin{equation}
C_m K_{m+1}\Delta(x)^{m+1-b},
\label{eq:smooth-107}
\end{equation} whose exponent is positive. Consequently all derivatives through order
\(m\) of the outer cutoff term are bounded independently of \(\rho_1\). Together with the inner
estimates, this gives a uniform \(C^m(K)\) bound depending only on \(K_{m+1}\), \(m\),
and the fixed dimensions and geometry.

\subsubsection{Completion of the rank induction}\label{sec:smooth-6-5}

The disjoint supports within each parity give
\begin{equation}
C_{\mathrm{ev}}L_{\mathrm{ev}}
+C_{\mathrm{odd}}L_{\mathrm{odd}}
=\sum_{\ell\geq0}\chi_\ell(\Delta)^2X=X
\label{eq:smooth-108}
\end{equation} off \(E_X\). On \(E_X\), both sides vanish. Concatenating
the two left sums and stacking the right sums gives width \(2(3N)=6N\).
Each left column belongs to \(\operatorname{Ran}X(t)\), since it is
either zero or a scalar multiple of a column of \(C_\ell(t)\).

Finally, undo the normalization \eqref{eq:smooth-90} by multiplying both final factors
by \(\sqrt B\). The exact product becomes the original \(X\), the flat set and images
are unchanged, and the norm bound becomes \eqref{eq:smooth-6} with input order
\(s_{m+1}\). This proves the assembly implication \begin{equation}
\mathrm{FT}(d,r,N_r)\Longrightarrow P(d,r)
\quad\text{with }W_r=6N_r
\label{eq:smooth-109}
\end{equation} on exactly the fixed domain \(U_*\).

Empty factors prove \(P(d,0)\) with \(R(d,0,m)=0\), \(A(d,0,m)=1\).
For each \(d\geq r\geq1\), \eqref{eq:smooth-66} and
\eqref{eq:smooth-109} give \(P(d,r)\) from \(P(d-1,r-1)\).
In particular, the construction near zeros of high finite order uses
only the finite-type assertion at rank \(r\).

Solving the recurrence gives \begin{equation}
N_r=\frac{6^r-1}{5},\qquad
W_r=\frac{6^{r+1}-6}{5}.
\label{eq:smooth-110}
\end{equation} This proves Theorem~\ref{thm:image-factors}.

\section{Relations on the full parameter domain and ordinary flatness}\label{sec:flatness}

\setcounter{equation}{0}
\renewcommand{\theequation}{F.\arabic{equation}}
\renewcommand{\theHequation}{F.\arabic{equation}}

\subsection*{Statements and conventions}\label{flatness-setup-1}

Write \(W\) for the nonempty open interval \(I\) in
Theorem~\ref{thm:relations}. Let \(Y\subset\mathbb R^k\) be open,
with \(k\geq0\) finite. Either set may be unbounded and \(Y\) may
be disconnected. We work over \(\mathbb R\).

For finite nonnegative integers \(p,q\), suppose \begin{equation}
A\in C^\infty(W;\mathbb R^{p\times q}),\qquad
B\in C^\infty(W\times Y;\mathbb R^q),\qquad
A(x)B(x,y)=0.                                      \label{eq:flatness-1}
\end{equation} We seek smooth \(C\) and \(H\) with \(AC=0\) and
\(B=CH\). Near each \(x_0\in W\), the local factors have domains
\[C:V\longrightarrow\mathbb R^{q\times w_q},\qquad
  H:V\times Y\longrightarrow\mathbb R^{w_q}\]
for one open interval \(V\subset W\) containing \(x_0\).
Globally we allow twice the width,
\[C:W\longrightarrow\mathbb R^{q\times 2w_q},\qquad
  H:W\times Y\longrightarrow\mathbb R^{2w_q}.\]
The global construction will prove that, under coordinate pullback,
  \begin{equation}
  C^\infty(W\times Y)\ \text{is a flat }C^\infty(W)\text{-module}.       \label{eq:flatness-2}
  \end{equation}
The local construction will prove that
  \begin{equation}
  \mathcal E_{1+k}\ \text{is a flat }\mathcal E_1\text{-module}
  \quad(k\geq0).                                                      \label{eq:flatness-3}
  \end{equation}

We may pad with zero columns. If \(q=0\), all factors have width zero.
If \(Y=\varnothing\), the target module is zero. For \(k=0\) the only
nonempty parameter domain is \(Y=\mathbb R^0=\{*\}\).

\subsection*{The analytic input}\label{flatness-setup-2}

Apply Theorem~\ref{thm:image-factors} at order \(m=0\). If
\[X:(-2,2)\longrightarrow
\operatorname{HS}(\mathscr H,\mathbb R^d)\] is norm-smooth and has rank at most
\(r\leq d\), then it has smooth factors
\[\widetilde C:(-9/8,9/8)\longrightarrow\mathbb R^{d\times W_r},
\qquad
\widetilde L:(-9/8,9/8)\longrightarrow
\operatorname{HS}(\mathscr H,\mathbb R^{W_r})\] with \begin{equation}
X=\widetilde C\widetilde L,\qquad
\operatorname{Ran}\widetilde C(t)\subseteq\operatorname{Ran}X(t)
\quad\text{for every }t\in(-9/8,9/8).                  \label{eq:flatness-4}
\end{equation} Only the product, the image containment and the width
enter the proof below.

\subsection*{From operator curves to relations}\label{flatness-setup-3}

We write \(B(x,y)=F(x)\Gamma(y)\), with \(F\) a single smooth
Hilbert--Schmidt curve satisfying \(AF=0\) and \(\Gamma\) a smooth
vector on all of \(Y\). This separates the base and parameter
variables before factorization. Applying \eqref{eq:flatness-4}
locally to \(F\) gives \(F=CL\) with \(AC=0\), since
\(\operatorname{Ran}C(x)\subseteq\operatorname{Ran}F(x)\).
We glue the local pairs in two groups, then evaluate \(L(x)\)
on \(\Gamma(y)\). The result is a finite expression for \(B\)
valid on \(W\times Y\).

\subsection{Encoding the parameter family in a Hilbert space}\label{sec:flatness-1}

\textbf{Coding lemma.} For the data in \eqref{eq:flatness-1}, there are a real Hilbert
space \(\mathscr H\) and norm-smooth maps
\[F:W\longrightarrow\operatorname{HS}(\mathscr H,\mathbb R^q),\qquad
\Gamma:Y\longrightarrow\mathscr H\]
such that on \(W\times Y\),
\begin{equation}
A(x)F(x)=0,\qquad F(x)\Gamma(y)=B(x,y).                \label{eq:flatness-5}
\end{equation}

The cases \(q=0\) and \(Y=\varnothing\) admit zero maps immediately. For \(k=0\) and
\(Y=\{*\}\), take \(\mathscr H=\mathbb R\), \[F(x)t=tB(x,*),\qquad \Gamma(*)=1.\] These
maps satisfy \eqref{eq:flatness-5} and the stated smoothness. We prove the remaining
case \(k\geq1\), \(q\geq1\), \(Y\ne\varnothing\).

\subsubsection{Localization and Fourier coefficients}\label{sec:flatness-1-1}

Choose a compact interval exhaustion
\[K_m\subset\operatorname{int}K_{m+1}\subset W,\qquad
\bigcup_{m\geq1}K_m=W,\] such that every compact subset of \(W\) is contained in some
\(K_m\). For \(b\in C^\infty(W;\mathbb R^q)\), put \begin{equation}
p_m(b)=\max_{0\leq a\leq m}\sup_{x\in K_m}\|b^{(a)}(x)\|_{\mathbb R^q}.
                                                               \label{eq:flatness-6}
\end{equation} These seminorms form an increasing defining sequence for the compact-open smooth topology.

Choose a countable locally finite cover of \(Y\) by bounded open rectangular boxes
\(Q_j\) with \(\overline{Q_j}\subset Y\), and a smooth partition of unity
\begin{equation}
\psi_j\in C_c^\infty(Q_j),\qquad
\sum_{j\geq1}\psi_j=1 \text{ on }Y.                              \label{eq:flatness-7}
\end{equation} We need local finiteness only in \(Y\).
Choose \(\chi_j\in C_c^\infty(Q_j)\) equal to one on a neighborhood of
\(\operatorname{supp}\psi_j\).

Identify opposite faces of \(Q_j\) to form a rectangular torus \(\mathbb T_j\). The
function \(G_j(x,y)=\chi_j(y)B(x,y)\) vanishes near the faces, so it
extends periodically to a smooth function on \(W\times\mathbb T_j\).

Use the real orthonormal trigonometric basis consisting of the constant
mode and a cosine and a sine for each pair of opposite nonzero frequencies.
Enumerate these modes as \((\varphi_{j,n})_{n\geq1}\) in nondecreasing maximum frequency
norm. The number of modes with frequency norm at most \(R\) is of order \((1+R)^k\). Thus, up to
constants depending on \(k\), \begin{equation}
1+n\asymp (1+|\nu(n)|_\infty)^k.                                \label{eq:flatness-8}
\end{equation} The side lengths of \(Q_j\) enter the derivative
constants. For each parameter multi-index \(\beta\),
\begin{equation}
\sup_{\mathbb T_j}|\partial_y^\beta\varphi_{j,n}|
\leq C_{j,\beta}(1+n)^{|\beta|}.                               \label{eq:flatness-9}
\end{equation}

Define the real vector coefficients by the compact integral \begin{equation}
b_{j,n}(x)=
\int_{\mathbb T_j}G_j(x,y)\varphi_{j,n}(y)\,d\mu_j(y),             \label{eq:flatness-10}
\end{equation} where \(d\mu_j\) is the measure used to normalize the basis.
Differentiation in \(x\) under this integral is valid in every order, so
\(b_{j,n}\in C^\infty(W;\mathbb R^q)\).

For every \(j,m,N\), \begin{equation}
\sup_{n\geq1}(1+n)^N p_m(b_{j,n})<\infty.                        \label{eq:flatness-11}
\end{equation} Indeed, repeated integration by parts, for example with powers of the
torus operator \(1-\Delta_y\), bounds the coefficient of every \(\partial_x^aG_j\),
\(a\leq m\), by an arbitrarily high negative power of \(1+|\nu(n)|_\infty\). All
required mixed derivatives are bounded on the compact set \(K_m\times\mathbb T_j\). Equation
\eqref{eq:flatness-8} converts the frequency bound to \eqref{eq:flatness-11}. The
constant mode contributes a single term.

Together, \eqref{eq:flatness-9} and \eqref{eq:flatness-11} show that \begin{equation}
G_j(x,y)=\sum_{n\geq1}b_{j,n}(x)\varphi_{j,n}(y)                 \label{eq:flatness-12}
\end{equation} converges absolutely and uniformly with every prescribed mixed derivative
on \(K_m\times\mathbb T_j\). Fourier uniqueness identifies the sum with \(G_j\).

Each coefficient satisfies the original relation,
\begin{equation}
\begin{aligned}
A(x)b_{j,n}(x)
&=\int_{\mathbb T_j}A(x)G_j(x,y)\varphi_{j,n}(y)\,d\mu_j(y)\\
&=0.
\end{aligned}                                                    \label{eq:flatness-13}
\end{equation} Indeed, \(A\) depends only on \(x\) and
\(A(x)G_j(x,\cdot)=0\) on the whole torus.

\subsubsection{Weights for all seminorms}\label{sec:flatness-1-2}

We need weights large enough to absorb the derivatives of the Fourier
modes, yet small enough to preserve rapid decay of the coefficients.
Fix a box \(j\) and write \(b_n=b_{j,n}\). Temporarily use \(w_n\)
for the weights \(w_{j,n}\), independently of the width \(w_q\).
By \eqref{eq:flatness-11} there are weights \(w_n\geq1\) such that
\begin{equation}
\frac{(1+n)^N}{w_n}\longrightarrow0
\quad\text{for every }N,
\qquad
(w_nb_n)_n \text{ still satisfies \eqref{eq:flatness-11}}.                         \label{eq:flatness-14}
\end{equation}

For an explicit construction, choose strictly increasing integers \(v_s\), \(s\geq1\),
with \(v_s\geq s\), so large that \begin{equation}
p_m(b_n)\leq(1+n)^{-3s}
\quad(n\geq v_s,\ 1\leq m\leq s).                              \label{eq:flatness-15}
\end{equation} To do so, apply \eqref{eq:flatness-11} with exponent
\(3s+1\) for the finitely many \(m\leq s\) and increase the threshold. Set
\[s(n)=\max\{s:v_s\leq n\},\] using \(s(n)=0\) before the first threshold, and let
\[w_n=(1+n)^{s(n)}.\] The maximum is finite, and \(s(n)\to\infty\). This proves the
first assertion of \eqref{eq:flatness-14}. For a fixed \(m\), once \(s(n)\geq m\),
equation \eqref{eq:flatness-15}, with \(s=s(n)\), gives
\[p_m(w_nb_n)\leq(1+n)^{-2s(n)}.\] Multiplication by any fixed power
of \(1+n\) leaves a bounded sequence, proving \eqref{eq:flatness-14}.

Restoring the index \(j\) gives weights \(w_{j,n}\) satisfying
\begin{equation}
M_{j,m}:=
\left(\sum_{n\geq1}p_m(w_{j,n}b_{j,n})^2\right)^{1/2}<\infty
\quad(j,m\geq1).                                                \label{eq:flatness-16}
\end{equation}

\subsubsection{Summing over boxes}\label{sec:flatness-1-3}

Set \begin{equation}
\alpha_j=\frac{2^{-j}}{1+\sum_{m=1}^j M_{j,m}}>0,\qquad
\mathscr H=\ell^2(\mathbb N\times\mathbb N;\mathbb R).             \label{eq:flatness-17}
\end{equation} For each fixed \(m\), \begin{equation}
\begin{aligned}
\sum_{j,n}\alpha_j^2p_m(w_{j,n}b_{j,n})^2
&=\sum_j\alpha_j^2 M_{j,m}^2\\
&\leq \sum_{j<m}\alpha_j^2 M_{j,m}^2+
        \sum_{j\geq m}4^{-j}<\infty.
\end{aligned}                                                    \label{eq:flatness-18}
\end{equation}

On the coordinate vectors of \(\mathscr H\), define \begin{equation}
F(x)e_{j,n}=\alpha_jw_{j,n}b_{j,n}(x).                            \label{eq:flatness-19}
\end{equation} A square-summable family \(v_{j,n}\in\mathbb R^q\) defines an operator
from \(\mathscr H\) to \(\mathbb R^q\) by \[\xi\longmapsto\sum_{j,n}\xi_{j,n}v_{j,n};\]
the series is absolutely convergent by Cauchy--Schwarz, and its Hilbert--Schmidt norm
squared is \(\sum_{j,n}\|v_{j,n}\|^2\). Thus \eqref{eq:flatness-18} makes
\eqref{eq:flatness-19} a Hilbert--Schmidt operator at every \(x\).

For a finite coordinate set \(E\), let \(F_E\) retain the columns in \(E\)
and vanish on the others. Each \(F_E\) is norm-smooth. For \(a\leq m\),
the tail of \eqref{eq:flatness-18} bounds the squared supremum norm
on \(K_m\) of the omitted \(a\)-th derivative columns in
Hilbert--Schmidt norm. As \(E\) exhausts the coordinates, completeness
of \(C^m(K_m)\) gives a norm-smooth \(F\) on \(W\) with
\begin{equation}
F^{(a)}(x)e_{j,n}
=\alpha_jw_{j,n}b_{j,n}^{(a)}(x).                                \label{eq:flatness-20}
\end{equation}

By \eqref{eq:flatness-13}, \(A(x)F(x)\) is zero on the finitely supported vectors of
\(\mathscr H\). The matrix and the Hilbert--Schmidt operator are bounded, so density gives \begin{equation}
A(x)F(x)=0 \text{ on all of }\mathscr H
\quad\text{for every }x\in W.                                   \label{eq:flatness-21}
\end{equation}

\subsubsection{The parameter vector}\label{sec:flatness-1-4}

For \(y\in Q_j\), define \begin{equation}
\Gamma_{j,n}(y)=
\frac{\psi_j(y)\varphi_{j,n}(y)}{\alpha_jw_{j,n}},
                                                                  \label{eq:flatness-22}
\end{equation} and extend this coordinate by zero to \(Y\setminus Q_j\). Because
\(\psi_j\) is compactly supported inside \(Q_j\), the coordinate is a globally smooth
real function on \(Y\).

For each fixed \(j,\beta\), the product rule and \eqref{eq:flatness-9} give an integer
\(d_\beta\) and a finite constant such that \begin{equation}
\sup_{y\in Y}|\partial_y^\beta\Gamma_{j,n}(y)|
\leq \frac{C_{j,\beta}(1+n)^{d_\beta}}{\alpha_jw_{j,n}}.            \label{eq:flatness-23}
\end{equation} By the first part of \eqref{eq:flatness-14}, \begin{equation}
\sum_{n\geq1}\sup_{y\in Y}
|\partial_y^\beta\Gamma_{j,n}(y)|^2<\infty
\quad\text{for each fixed }j,\beta.                              \label{eq:flatness-24}
\end{equation} For example, dominate the quotient in \eqref{eq:flatness-23}, apart from
a finite initial segment, by a constant times \((1+n)^{-2}\).

Every derivative in \eqref{eq:flatness-22} is supported in
\(\operatorname{supp}\psi_j\). Only finitely many such supports meet
a compact \(K\subset Y\), so \eqref{eq:flatness-24} implies
\begin{equation}
\sum_{j,n}\sup_{y\in K}
|\partial_y^\beta\Gamma_{j,n}(y)|^2<\infty
\quad(K\subset Y\text{ compact}).                               \label{eq:flatness-25}
\end{equation} Thus even if \(\alpha_j^{-1}\) is unbounded, the
finite-coordinate sums and all their derivatives converge locally
uniformly in \(\mathscr H\). They define a norm-smooth
\(\Gamma:Y\to\mathscr H\) with the indicated derivatives.

\subsubsection{Exact reconstruction on the entire product}\label{sec:flatness-1-5}

For each \((x,y)\), the series defining \(F(x)\Gamma(y)\) is absolutely convergent,
since \[\sum_{j,n}\|F(x)e_{j,n}\|\,|\Gamma_{j,n}(y)|
\leq \|F(x)\|_{\mathrm{HS}}\|\Gamma(y)\|_{\mathscr H}.\] Only finitely many \(j\) have
\(\psi_j(y)\ne0\). Using \eqref{eq:flatness-12}, \eqref{eq:flatness-19}, and
\eqref{eq:flatness-22}, we therefore obtain \begin{equation}
\begin{aligned}
F(x)\Gamma(y)
&=\sum_j\psi_j(y)\sum_n b_{j,n}(x)\varphi_{j,n}(y)\\
&=\sum_j\psi_j(y)\chi_j(y)B(x,y)\\
&=\sum_j\psi_j(y)B(x,y)=B(x,y).
\end{aligned}                                                    \label{eq:flatness-26}
\end{equation} Here each summand is zero outside its box and
\(\psi_j\chi_j=\psi_j\). Together with \eqref{eq:flatness-21} this
proves the coding lemma on \(W\times Y\).

\subsection{Local factors in the kernel}\label{sec:flatness-2}

Suppose more generally that \begin{equation}
F\in C^\infty(W;\operatorname{HS}(\mathscr H,\mathbb R^q)),
\qquad A F=0, \qquad q\geq1.                                   \label{eq:flatness-27}
\end{equation} Fix \(x_0\in W\). Choose \(s>0\) with \([x_0-2s,x_0+2s]\subset W\), and
set \(X(t)=F(x_0+st)\) for \(-2<t<2\). Apply \eqref{eq:flatness-4}
with \(d=r=q\), since the output dimension bounds the rank.
Returning to \(x\) gives smooth factors on \(V=(x_0-9s/8,x_0+9s/8)\),
\begin{equation}
C:V\to\mathbb R^{q\times w_q},\qquad
L:V\to\operatorname{HS}(\mathscr H,\mathbb R^{w_q}),
\qquad F=CL.                                                     \label{eq:flatness-28}
\end{equation} At every point of \(V\), \[\operatorname{Ran}C(x)
\subseteq\operatorname{Ran}F(x)
\subseteq\ker A(x).\] Consequently \begin{equation}
A C=0\quad\text{on }V.                                         \label{eq:flatness-29}
\end{equation} This holds even at rank drops and zeros. For the curve
constructed in Section~\ref{sec:flatness-1}, the same interval \(V\)
works for every Fourier column.

\subsection{Global factors by two-color gluing}\label{sec:flatness-3}

Suppose an open interval cover \((V_\alpha)\) of \(W\)
carries smooth factors \[C_\alpha:V_\alpha\to\mathbb R^{q\times N},\qquad
L_\alpha:V_\alpha\to\operatorname{HS}(\mathscr H,\mathbb R^N)\] of the same \(F\), with
\(AC_\alpha=0\) and pointwise left-image containment in \(\operatorname{Ran}F\). The
width \(N\) and the input Hilbert space are fixed. We construct width \(2N\) factors on
all \(W\). In the application, \(N=w_q\) and the local factors come from
Section~\ref{sec:flatness-2}.

\subsubsection{An adapted interval chain}\label{sec:flatness-3-1}

For \(x\in W\), set \begin{equation}
\ell(x)=\sup_\alpha
\min\{1,\operatorname{dist}(x,\mathbb R\setminus V_\alpha)\}.       \label{eq:flatness-30}
\end{equation} An empty complement contributes the constant one.
The supremum of these 1-Lipschitz functions is 1-Lipschitz, and
the cover gives \(0<\ell\leq1\). If \(W\ne\mathbb R\), then
\(V_\alpha\subset W\) gives
\begin{equation}
\ell(x)\leq\operatorname{dist}(x,\mathbb R\setminus W).             \label{eq:flatness-31}
\end{equation}

Let \(h=1/32\) and choose \(x_0\in W\). Generate nodes in both directions by
\begin{equation}
x_{i+1}=x_i+h\ell(x_i)\quad(i\geq0),\qquad
x_{i-1}=x_i-h\ell(x_i)\quad(i\leq0).                              \label{eq:flatness-32}
\end{equation} The nodes stay in \(W\) by \eqref{eq:flatness-31}, or
trivially when \(W=\mathbb R\). They increase strictly and have no
interior accumulation point, since \(\ell\) is bounded below by a
positive constant near each point of \(W\). Their limits are therefore
the finite or infinite endpoints of \(W\).

Put \(g_i=x_{i+1}-x_i>0\). For each \(i\), either adjacent gap is generated at \(x_i\)
itself or at the neighboring endpoint. In the second case the Lipschitz inequality gives
\[g\leq h(\ell(x_i)+g).\] In both cases, \begin{equation}
g_{i-1},g_i\leq \frac{h}{1-h}\ell(x_i).                           \label{eq:flatness-33}
\end{equation} Choose \(\alpha_i\) such that \begin{equation}
\operatorname{dist}(x_i,\mathbb R\setminus V_{\alpha_i})
>\frac34\ell(x_i).                                               \label{eq:flatness-34}
\end{equation} This is possible even if the supremum in \eqref{eq:flatness-30} is not
attained.

Define \[U_i=(x_i-\tfrac34g_{i-1},\,x_i+\tfrac34g_i).\] By \eqref{eq:flatness-33},
\[\max\{\tfrac34g_{i-1},\tfrac34g_i\}
\leq\frac{3h}{4(1-h)}\ell(x_i)<\frac34\ell(x_i).\] Consequently the finite closed
interval \(\overline{U_i}\) is a compact subset of \(V_{\alpha_i}\). Neighboring
intervals \(U_i\) cover the node gap between them. Non-neighboring closures are
disjoint: the gap between \(\overline{U_i}\) and \(\overline{U_{i+2}}\) has length
\((g_i+g_{i+1})/4>0\). Also \(U_i\subset(x_{i-1},x_{i+1})\), so this cover is locally
finite on \(W\).

\subsubsection{A compactly supported square partition}\label{sec:flatness-3-2}

Use the smooth nondecreasing function \(\theta\) from
\eqref{eq:smooth-74}. On each gap \([x_i,x_{i+1}]\) set
\[\rho_i(x)=\cos\theta((x-x_i)/g_i),\qquad
\rho_{i+1}(x)=\sin\theta((x-x_i)/g_i)\]
and set all other \(\rho_j\) to zero there. These functions are
constant near the nodes, hence smooth on \(W\), and satisfy
\begin{equation}
\rho_i\in C_c^\infty(U_i),\qquad
\operatorname{supp}\rho_i
\subset[x_i-\tfrac58g_{i-1},\,x_i+\tfrac58g_i],\qquad
\sum_i\rho_i^2=1.                                               \label{eq:flatness-35}
\end{equation} The partition is locally finite with disjoint supports
within each parity. The gaps \(g_i\) are constants, so the cutoffs
require only Lipschitz control of \(\ell\).

\subsubsection{The two parity sums}\label{sec:flatness-3-3}

Write \(C_i,L_i\) for the chosen factors on \(V_{\alpha_i}\). Because of
\eqref{eq:flatness-35}, the products \(\rho_i C_i\) and \(\rho_i L_i\) extend smoothly
by zero to all of \(W\), in the full matrix and Hilbert--Schmidt norms. For
\(\varepsilon=0,1\), form \begin{equation}
C^\varepsilon=\sum_{i\equiv\varepsilon\!\!\!\pmod2}\rho_i C_i,
\qquad
L^\varepsilon=\sum_{i\equiv\varepsilon\!\!\!\pmod2}\rho_i L_i.
                                                                  \label{eq:flatness-36}
\end{equation} The sums are locally finite and norm-smooth.
At each point at most one term per parity is nonzero, so
\[C^\varepsilon L^\varepsilon
=\sum_{i\equiv\varepsilon\!\!\!\pmod2}\rho_i^2 C_iL_i.\] Set
\[C=[C^0,C^1],\qquad L=\begin{pmatrix}L^0\\L^1\end{pmatrix}.\]
Both right factors act on \(\mathscr H\), so \(L\) is well defined and
\begin{equation}
CL=\sum_i\rho_i^2F=F,\qquad AC=0
\quad\text{on all of }W.                                       \label{eq:flatness-37}
\end{equation} Each column of \(C(x)\) belongs to
\(\operatorname{Ran}F(x)\). Using just the two parity sums keeps the
width at \(2N\) for the entire countable cover.

\subsection{Lifting the original relation}\label{sec:flatness-4}

For the curve \(F\) from the coding lemma, Sections~\ref{sec:flatness-2}
and~\ref{sec:flatness-3} give factors of width \(N=w_q\) on \(D=V\)
or \(N=2w_q\) on \(D=W\). In both cases
\[F=CL,\qquad AC=0
\quad\text{on }D.\] Define \begin{equation}
H(x,y)=L(x)\Gamma(y),\qquad (x,y)\in D\times Y.                    \label{eq:flatness-38}
\end{equation} Evaluation is a continuous bilinear map, with
\[\|L\xi\|\leq\|L\|_{\mathrm{op}}\|\xi\|
\leq\|L\|_{\mathrm{HS}}\|\xi\|.\] Since both arguments are norm-smooth,
\(H\) is jointly smooth. The bilinear product rule gives, for every
\(a\geq0\) and parameter multi-index \(\beta\),
\begin{equation}
\partial_x^a\partial_y^\beta H(x,y)
=L^{(a)}(x)\,\partial_y^\beta\Gamma(y).                           \label{eq:flatness-39}
\end{equation}

Equations \eqref{eq:flatness-26} and \eqref{eq:flatness-37}, or \eqref{eq:flatness-28},
give the exact identity \begin{equation}
B(x,y)=F(x)\Gamma(y)=C(x)H(x,y)
\quad\text{on }D\times Y.                                      \label{eq:flatness-40}
\end{equation} Writing the columns of \(C\) as \(c^\nu\) and the components of \(H\) as
\(h_\nu\), this says \begin{equation}
B_i=\sum_{\nu=1}^N c_i^\nu h_\nu,\qquad
\sum_{i=1}^q A_{\lambda i}c_i^\nu=0
\quad(1\leq i\leq q,\ 1\leq\lambda\leq p).                       \label{eq:flatness-41}
\end{equation} The second identity holds for every \(\nu\).
Locally, the interval \(V\) depends only on \(F\) and \(x_0\), so it
works for all \(y\in Y\) and every component of \(B\).
Globally, the same construction works on \(W\times Y\).
This proves Theorem~\ref{thm:relations}.

\subsection{Finite rows over global rings and germ rings}\label{sec:flatness-5}

For a commutative ring \(R\), an \(R\)-algebra \(T\), and a finite row
\(a=(a_1,\ldots,a_q)\in R^q\), write \begin{equation}
K_R(a)=\ker(R^q\xrightarrow{\,a\,}R),\qquad
K_T(a)=\ker(T^q\xrightarrow{\,a\,}T).                             \label{eq:flatness-42}
\end{equation} There is a canonical map \(K_R(a)\otimes_R T\to T^q\). Its image always
lies in \(K_T(a)\).

\subsubsection{Global relation equality}\label{sec:flatness-5-1}

Take \[R=C^\infty(W),\qquad T=C^\infty(W\times Y).\] For any \(b\in K_T(a)\), apply the
global assertion of Section~\ref{sec:flatness-4} with the one-row matrix \(A=a\) and
\(B=b\). It provides a finite expression \[b=\sum_{\nu=1}^{2w_q}c^\nu h_\nu,\qquad
c^\nu\in K_R(a),\quad h_\nu\in T.\] Therefore \begin{equation}
K_T(a)=\operatorname{im}\bigl(K_R(a)\otimes_R T\longrightarrow T^q\bigr)
\quad\text{for every finite }q.                                \label{eq:flatness-43}
\end{equation}

\subsubsection{Germ relations on a common product}\label{sec:flatness-5-2}

Now take \(R=\mathcal E_1\) and \(T=\mathcal E_{1+k}\). Let \(a\in R^q\) and
\(b\in T^q\) satisfy \(ab=0\). Choose representatives of all \(a_i\)
near zero and all \(b_i\) near \((0,0)\). Their domains have a common
product neighborhood since the row is finite. The germ identity means
that \(\sum_i a_i(x)b_i(x,y)\) vanishes near \((0,0)\).
Shrink the product to lie in this zero neighborhood, writing it as
\[W\times Y,\qquad 0\in W\subset\mathbb R,\quad 0\in Y\subset\mathbb R^k,\] with \(W\)
an open interval and \(Y\) open.

Apply the local assertion of Section~\ref{sec:flatness-4} at \(x_0=0\). It produces one
interval \(V\ni0\) and functions \(c^\nu\in C^\infty(V;\mathbb R^q)\)
and \(h_\nu\in C^\infty(V\times Y)\) satisfying
\begin{equation}
b_i(x,y)=\sum_{\nu=1}^{w_q}c_i^\nu(x)h_\nu(x,y),\qquad
\sum_{i=1}^q a_i(x)c_i^\nu(x)=0.                                \label{eq:flatness-44}
\end{equation} Taking germs gives \eqref{eq:flatness-43} for
\(R=\mathcal E_1\), \(T=\mathcal E_{1+k}\) and every finite \(q\).
For \(k=0\) the ring map is the identity.

\subsection{Ordinary ideal presentations and finite balancing}\label{sec:flatness-6}

Fix either pair of rings \(R,T\) from Section~\ref{sec:flatness-5}. Let
\[I=(a_1,\ldots,a_q)\subset R\] be any finitely generated ideal. Its ordinary
presentation is \[K_R(a)\longrightarrow R^q\longrightarrow I\longrightarrow0,\] where
the \(i\)-th basis vector maps to \(a_i\). Right exactness of ordinary tensor product
gives \begin{equation}
I\otimes_R T\cong
T^q/\operatorname{im}(K_R(a)\otimes_R T).                         \label{eq:flatness-45}
\end{equation}

The natural map \[\mu_I:I\otimes_R T\longrightarrow T,\qquad
u\otimes t\longmapsto ut\] is induced on the quotient \eqref{eq:flatness-45} by the row
map \(a:T^q\to T\). Consequently \begin{equation}
\ker\mu_I\cong
K_T(a)/\operatorname{im}(K_R(a)\otimes_R T)=0                     \label{eq:flatness-46}
\end{equation} by \eqref{eq:flatness-43}.

Explicitly, balancing writes each element of \(I\otimes_R T\) as
\(\sum_i a_i\otimes b_i\), since the \(a_i\) generate \(I\).
If multiplication sends this sum to zero, then \(b\in K_T(a)\).
Use Section~\ref{sec:flatness-5} to write
\(b_i=\sum_\nu c_i^\nu h_\nu\) with \(\sum_i a_i c_i^\nu=0\).
Balancing again gives
\begin{equation}
\begin{aligned}
\sum_i a_i\otimes b_i
&=\sum_{i,\nu}a_i\otimes c_i^\nu h_\nu\\
&=\sum_\nu\left(\sum_i a_i c_i^\nu\right)\otimes h_\nu\\
&=0.
\end{aligned}                                                    \label{eq:flatness-47}
\end{equation} All sums are finite and each \(a_i c_i^\nu\) belongs to \(I\).

Equivalently, from \(0\to I\to R\to R/I\to0\) and freeness of \(R\), \begin{equation}
\operatorname{Tor}_1^R(R/I,T)
\cong\ker(I\otimes_R T\to T)=0
\quad\text{for every finitely generated ideal }I.                \label{eq:flatness-48}
\end{equation} The case \(I=0\), including the empty generating row, is immediate.

\subsection{The ideal criterion for flatness}\label{sec:flatness-7}

\textbf{Lemma.} Let \(R\) be a commutative unital ring and \(M\) an \(R\)-module. If
\(I\otimes_R M\to M\) is injective for every finitely generated ideal \(I\subset R\),
then \(M\) is flat.

\textbf{Proof.} We first prove by induction on \(s\) that
\begin{equation}
N\otimes_R M\longrightarrow R^s\otimes_R M
\quad\text{is injective}                                       \label{eq:flatness-49}
\end{equation} for every finitely generated submodule \(N\subset R^s\).
The case \(s=0\) is immediate and \(s=1\) is the hypothesis.

Suppose \(s>1\) and project \(N\) onto the last coordinate. Its image
is a finitely generated ideal \(I\). Its kernel
\(K=N\cap(R^{s-1}\times\{0\})\) may be infinitely generated.
If \(z\in N\otimes_R M\) maps to zero in \(M^s\), its image in
\(I\otimes_R M\) maps to zero in \(M\), and so is zero by hypothesis. Right exactness
applied to \(K\to N\to I\to0\) gives a preimage \[w\in K\otimes_R M\] of \(z\).

Write \(w\) as a finite sum and let \(K_0\subset K\) be generated by
its \(K\)-entries. Let \(w_0\in K_0\otimes_R M\) be the same expression.
Its image in \(M^{s-1}\) vanishes because under the split inclusion into \(M^s\) it
is the zero image of \(z\). Since \(K_0\subset R^{s-1}\) is finitely generated, the
induction hypothesis gives \(w_0=0\). Thus \(w=0\) and \(z=0\), proving
\eqref{eq:flatness-49}.

Now let \(N\) be any submodule of a free module \(F\).
A tensor \(z\in N\otimes_R M\) uses finitely many vectors
\(n_1,\ldots,n_t\in N\), each supported on finitely many coordinates.
Let \(F_0\cong R^s\) be the corresponding finite free direct summand,
and let \(N_0\subset F_0\) be generated by these vectors. The same expression defines
\(z_0\in N_0\otimes_R M\) mapping to \(z\). If \(z\) maps to zero in \(F\otimes_R M\),
then \(z_0\) maps to zero in \(F_0\otimes_R M\), since the inclusion of that summand
remains split after tensoring. By \eqref{eq:flatness-49}, \(z_0=0\), and hence \(z=0\).
Therefore tensoring with \(M\) preserves the inclusion of every submodule into every
free module.

For any \(R\)-module \(Q\), choose a free presentation
\[0\longrightarrow N\longrightarrow F\longrightarrow Q\longrightarrow0.\] The ordinary
Tor exact sequence and freeness of \(F\) give \[\operatorname{Tor}_1^R(Q,M)
\cong\ker(N\otimes_R M\to F\otimes_R M)=0.\]
Taking \(Q=V/U\) and applying the Tor sequence to \(0\to U\to V\to V/U\to0\)
shows that tensoring with \(M\) preserves every injection. Thus \(M\) is flat.
\(\square\)

\subsection{Flatness conclusions}\label{sec:flatness-8}

For both pairs of rings, \eqref{eq:flatness-46} verifies the ideal
criterion for every finitely generated ideal, with no bound on the
number of generators. The global relations in
Section~\ref{sec:flatness-5-1} give \eqref{eq:flatness-2} on all of
\(W\times Y\), including the zero module for \(Y=\varnothing\).
The common representatives in Section~\ref{sec:flatness-5-2} give
\eqref{eq:flatness-3} on germs. This proves Theorem~\ref{thm:flatness}.

\section{Dimension threshold and submersion nonflatness}
\label{sec:dimension-threshold}

The planar companion proves nonflatness for both the global projection
and the point-germ map in base dimension two
\cite[Theorem~1]{ZengPlanar2026}. The higher-dimensional companion
proves global and stalkwise nonflatness for submersions with base
dimension at least three and positive-dimensional fibers
\cite[Corollary~7.7]{ZengNonflatness2026}.

\begin{theorem}[Dimension threshold and submersion nonflatness]
\label{thm:dimension-threshold}
All rings below are rings of real smooth functions, and all tensor
products are ordinary algebraic tensor products.
\begin{enumerate}
\item
Let \(m\geq0\) and \(r\geq1\) be finite integers. Each of the
coordinate pullbacks
\[
 C^\infty(\R^m)\longrightarrow C^\infty(\R^{m+r}),
 \qquad
 \E_m\longrightarrow\E_{m+r}
\]
is flat if and only if \(m\leq1\).
\item
Let \(p:M^{m+r}\to N^m\) be a smooth submersion with
\(M\ne\varnothing\), \(m\geq2\), and \(r\geq1\).
Assume the manifolds are finite-dimensional, Hausdorff, second
countable and without boundary. Then
\[
 p^*:C^\infty(N)\longrightarrow C^\infty(M)
\]
is not flat. At every \(x\in M\), the map of smooth-germ rings
\[
 C^\infty_{p(x)}(N)\longrightarrow C^\infty_x(M)
\]
is also not flat. Surjectivity of \(p\) is not required.
\end{enumerate}
\end{theorem}

\begin{proof}
For \(m=0\), the base ring in either map is \(\R\), so flatness
is immediate. For \(m=1\), apply Theorem~\ref{thm:flatness}.
For \(m=2\) and \(r=1\), use the two nonflatness assertions of
\cite[Theorem~1]{ZengPlanar2026}.
For every \(r>1\), constant extension in the last \(r-1\) fiber
coordinates followed by evaluation at zero exhibits
\(C^\infty(\R^3)\) as a \(C^\infty(\R^2)\)-module direct
summand of \(C^\infty(\R^{2+r})\). The same maps exhibit
\(\E_3\) as an \(\E_2\)-module direct summand of \(\E_{2+r}\).
Since a direct summand of a flat module is flat, nonflatness
persists for every positive finite fiber dimension.
For \(m\geq3\), the two assertions follow from
\cite[Corollary~7.7]{ZengNonflatness2026}, applied to the
coordinate projection. This proves the first part.

At each source point the submersion theorem identifies the germ
map with \(\E_m\to\E_{m+r}\), so the first part gives stalkwise
nonflatness. To prove global nonflatness, we extend one obstructing
relation by cutoffs. This also covers submersions onto surfaces.

Fix \(x_0\in M\). By the ordinary equational criterion for
flatness, the nonflat germ map has a finite row \(a=(a_1,\ldots,a_q)\)
and a column \(b=(b_1,\ldots,b_q)^{\mathsf T}\) such that
\[
 \sum_{i=1}^q (a_i\circ p)b_i=0
\]
as a source germ, but \(b\) is not a finite linear combination,
with source-germ coefficients, of base-germ syzygies of \(a\).
Choose charts \(U\ni p(x_0)\) and \(V\ni x_0\) with \(p(V)\subset U\)
and representatives of \(a\) on \(U\) and \(b\) on \(V\) satisfying
the identity on \(V\). Take \(\chi\in C_c^\infty(V)\) equal to one
near \(x_0\), and \(\eta\in C_c^\infty(U)\) equal to one on a
neighborhood of the compact set \(p(\operatorname{supp}\chi)\).
Extend \(\eta a_i\) by zero to \(A_i\in C^\infty(N)\), and
\(\chi b_i\) by zero to \(B_i\in C^\infty(M)\). Then
\[
 \sum_{i=1}^q (A_i\circ p)B_i=0
\]
globally, and the germs of \(A\) and \(B\) at the chosen points
are the original \(a\) and \(b\).

Put \(I=(A_1,\ldots,A_q)\subset C^\infty(N)\) and
\[
 \tau=\sum_{i=1}^q A_i\otimes B_i
 \in I\otimes_{C^\infty(N)}C^\infty(M).
\]
Multiplication sends \(\tau\) to zero. If \(\tau=0\), the ordinary
ideal presentation used in Section~\ref{sec:flatness-6} would give
finitely many global base syzygies \(c^\nu\) of \(A\) and
coefficients \(h_\nu\in C^\infty(M)\) with
\[
 B_i=\sum_\nu(c_i^\nu\circ p)h_\nu.
\]
Taking germs at \(x_0\) would give the excluded finite
factorization of \(b\). Thus \(\tau\ne0\) belongs to the kernel of
\(I\otimes_{C^\infty(N)}C^\infty(M)\to C^\infty(M)\), which proves
global nonflatness.
\end{proof}

If \(r=0\), the submersion is a local diffeomorphism and all its
maps on germs are isomorphisms.

\section*{Acknowledgments}

The author used AI tools to develop arguments, draft and revise the
manuscript, and check proofs and references. The author takes
responsibility for the mathematical content.

\end{document}